\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array,graphicx}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Seafloor GPS Catches What Land GPS Misses on Giant Earthquake Faults},
  pdfauthor={Dave Goel}
}

\newcommand{\namedthmname}{}
\newtheorem*{namedthmx}{\namedthmname}
\newenvironment{namedthm}[1]{\renewcommand{\namedthmname}{#1}\begin{namedthmx}}{\end{namedthmx}}

\newcolumntype{R}[1]{>{\raggedleft\arraybackslash}p{#1}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title[Seafloor GPS Catches What Land GPS Misses]{Seafloor GPS Catches What Land GPS Misses on Giant Earthquake Faults}
\author{Dave Goel}

\usepackage{enumitem}
\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25327996}{December 17, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/RWEGH.WJEJG}{mathpreprints.org/RWEGH.WJEJG}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Estimates of how strongly a subduction megathrust is locked near the trench, and of how the mantle relaxes after a great earthquake, usually rest on smoothing regularizers and assumed viscosity laws, so it is unclear what surface geodesy alone can certify. We give regularization-free answers based on convex duality. First, for finite-energy slip bases on a buried open fault (continuous piecewise-bilinear functions that vanish on the fault edge), we prove that the Galerkin stiffness matrix is symmetric positive definite and that, for homogeneous isotropic moduli, the traction-free surface strictly softens it in the Loewner order ($\mathbf{K}_{\mathrm{HS}} \prec \mathbf{K}_{\mathrm{WS}}$). Second, we replace smoothing by the stress-shadow polytope $\{\mathbf{0} \le \mathbf{s} \le V_{\mathrm{pl}}\mathbf{1},\ \mathbf{S}_{\mathrm{HS}}\mathbf{s} \ge \mathbf{0}\}$, prove zero duality gap and dual lower-bound certificates for the resulting second-order cone programs, and prove a dimension-free prediction-space bound for $\Delta\chi^2$ profile regions. Third, we give a test of afterslip against the data that is immune to unknown plate relocking and to a six-parameter reference-frame difference, with the Borell--TIS tail bound $\mathbb{P}(Z \ge \sqrt{D_{\mathrm{eff}}} + t) \le e^{-t^2/2}$, and extend it to viscous strain confined to cones around the coseismic stress, which yields a conditional upper bound on an effective mantle viscosity. On 2011--2020 Tohoku-oki data (209 onshore GNSS stations of GEONET and 6 seafloor GPS-acoustic sites, GNSS-A), onshore data alone stay below a Borell--TIS excess of $5$ for correlated noise lengths of $25$--$100$\,km ($+2.59$ to $+4.51$), while the six seafloor sites raise it to $+16.01$ to $+20.04$, and to $+11.08$ on the most conservative combined cone. Relaxation confined to the continental mantle wedge is rejected at Borell--TIS tail level $p \le 4.2\times 10^{-3}$ when viscous strain is aligned with the coseismic stress, but not at misalignment $\kappa = 0.25$. In synthetic benchmarks and in forecasts anchored to Cascadia and Nankai data, seafloor GNSS-A narrows the bounds on shallow locking and stressing by $55.8$--$85.8\%$.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/RWEGH.WJEJG}{mathpreprints.org/RWEGH.WJEJG} and \href{https://github.com/david44hello/paper_megathrust-slip-gauge/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-17, 22:09 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25327996}{doi:10.5281/zenodo.25327996} (latest \href{https://doi.org/10.5281/zenodo.25327995}{25327995}) $\cdot$ \href{https://github.com/david44hello/paper_megathrust-slip-gauge/tree/v1}{GitHub v1} (12:44 UTC) $\cdot$ \href{https://hexagonmath.org/2612.05141}{Hexagon 2612.05141}
\item \textbf{2026-12-20, 15:20 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25454814}{doi:10.5281/zenodo.25454814} $\cdot$ \href{https://github.com/david44hello/paper_megathrust-slip-gauge/tree/v2}{GitHub v2}
\item \textbf{2026-12-24, 04:30 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25548863}{doi:10.5281/zenodo.25548863} $\cdot$ \href{https://github.com/david44hello/paper_megathrust-slip-gauge/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 Lean~4 source: \url{https://github.com/david44hello/paper_megathrust-slip-gauge/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}

Great subduction megathrust earthquakes --- including the 2011 \(M_w\,9.0\) Tohoku-oki, 2010 \(M_w\,8.8\) Maule, and 2004 \(M_w\,9.2\) Sumatra-Andaman events --- account for the vast majority of global seismic moment release and tsunami devastation. Assessing the shallow tsunami-genic potential of currently locked subduction zones such as Cascadia and Nankai, and constraining deep mantle rheology from decadal postseismic deformation, hinge on two coupled geophysical inverse problems (Wang \& Tr\'ehu, 2016; Lindsey et al., 2021; Wang et al., 2012):

\begin{enumerate}
\tightlist
\item
  \textbf{Interseismic Shallow-Trench Stress-Shadow Ambiguity:} Onshore Global Navigation Satellite System (GNSS) networks lie \(50\text{--}150\,\mathrm{km}\) landward of the oceanic trench. Standard regularized slip-deficit inversions impose Laplacian smoothing (\(\lambda\|\nabla^2 s\|_2^2\)) or Gaussian priors that obscure the distinction between a \emph{frictionally locked shallow megathrust} storing elastic strain energy and a \emph{frictionless, creeping shallow trench} passively held back in the elastic stress shadow of a locked downdip asperity (Herman et al., 2018; Lindsey et al., 2021; Wang et al., 2026).
\item
  \textbf{Postseismic Afterslip vs.~Three-Dimensional Mantle Viscoelasticity:} Decadal postseismic surface displacements combine megathrust afterslip, ongoing plate relocking, onshore--offshore reference-frame offsets, crustal/mantle elastic layering, and distributed 3D viscoelastic relaxation in both the continental mantle wedge and sub-slab oceanic mantle (Ozawa et al., 2011; Sun et al., 2014; Iinuma et al., 2016; Freed et al., 2017; Agata et al., 2019; Watanabe et al., 2021). Traditional separations rely on parametric Maxwell, Burgers, or power-law rheologies paired with regularized afterslip, leaving open what surface geodesy certifies without spatial smoothing or fixed viscosity laws.
\end{enumerate}

Classical extremal-bound inverse theory (Parker, 1994; Stark \& Parker, 1995) introduced convex optimization for regularization-free functional bounds. Here we unify that convex-analytic philosophy with conforming finite-energy half-space elastostatics, exact affine relocking- and frame-nuisance reduction under finite-sample Gaussian concentration, and 3D constitutive viscoelastic misalignment cones benchmarked directly against coupled finite-grid 3D Maxwell stress redistribution.

\subsection*{Summary of Contributions}
\addcontentsline{toc}{subsection}{Summary of Contributions}

\begin{itemize}
\tightlist
\item
  \textbf{Theorem 1 \& Conforming Finite-Energy Validation (Section 2):} Working strictly on conforming finite-energy slip bases \(\psi_k \in H^{1/2}_{00}(\Gamma)\) (continuous piecewise-bilinear hats vanishing on \(\partial\Gamma\)) over an open buried fault patch with connected cut domain \(\Omega\setminus\overline{\Gamma}\), we prove unconditional Betti symmetry and positive definiteness (\(\mathbf{K}_\Omega = \mathbf{K}_\Omega^\top \succ 0\)) and, for homogeneous elastic moduli, strict geometry-matched Loewner free-surface softening (\(\mathbf{K}_{\mathrm{HS}} \prec \mathbf{K}_{\mathrm{WS}}\)) via Minimum Potential Energy and real-analytic unique continuation. We report joint whole-space and Mindlin half-space image quadrature refinement checks across \(q = q_{\mathrm{img}} \in \{4, 8, 12\}\) (\(0.012\%\text{--}0.088\%\) drift from \(q=8\) to \(12\)), document explicitly the tangent-plane self-cell approximation on prescribed circular-arc regional slab surrogates (motivated by regional dip ranges in Hayes et al., 2018) plus \(q_{\mathrm{img}} = 10 \to 14\) and \(q_G = 12 \to 16\) refinement checks on all production meshes, document honestly the \(60/1{,}260\) overlapping-hat positive off-diagonal entries of \(Q_1\) conforming bases (keeping M-matrix inverse-positivity conditional on \(Z\)-matrix discretizations), and quantify \(+33.8\%\text{ to }+48.7\%\) free-surface shadow amplification across four planar and curved regional slab configurations.
\item
  \textbf{Theorems 2 \& 4 (Sections 3 and 5):} We formulate the convex stress-shadow polytope \(\mathcal{K}_{\mathrm{mech}}^+ = \{\mathbf{s} \in [0, V_{\mathrm{pl}}]^N : \mathbf{S}_{\mathrm{HS}}\mathbf{s} \ge \mathbf{0}\}\) with exact strong SOCP duality and prove the deterministic \(O(1)\) prediction-space perturbation bound for \(\Delta\chi^2 = 4.0\) profile regions, solved exclusively with interior-point Clarabel SOCPs (Goulart \& Chen, 2024; distinguishing profile regions honestly from exact frequentist boundary coverage).
\item
  \textbf{Theorem 3 \& Aligned Multi-Variant Tohoku Audit (Section 4):} We establish exact relocking-shift equivalence for fixed-dip cones, extend it via explicit continuous convex-hull multi-dip relocking variables inside convex SOCPs, project out a 6-parameter linearized differential onshore rigid-body/tilt subspace (Diff-6DOF, eliminating the Okhotsk-vs-Eurasia plate-frame difference between primary Japanese datasets), and prove uniform Borell--TIS concentration for any closed convex null set in the projected, whitened space. On exact-endpoint common-window aligned 2011--2020 Tohoku data (\(209\) GEONET + \(6\) GNSS-A, empirical residual variogram \(70.9\text{--}121.3\,\mathrm{km}\)) and an exact three-layer stratified elastic propagator (\(0/20\) true three-layer and \(0/500\) unified \(D_{\mathrm{eff}}=639\) Monte Carlo false positives), onshore data alone remain below excess \(5.0\) across all correlated lengths (\(25, 50, 100\,\mathrm{km}\)), whereas six seafloor beacons lift Borell excess by \(+11.85\text{ to }+15.98\) (to \(+11.08\) on the unified \(840\)-column homogeneous-plus-stratified multi-dip union cone and \(+8.93\) on a finer \(20\times 14\) homogeneous multi-dip mesh, every rejection carrying an independently checked strictly feasible polar dual with zero positive ray violations).
\item
  \textbf{Theorem 5, Full-Domain Clarabel Bounds \& 3D Maxwell Benchmark (Section 6):} Using the exact same unified \(840\)-column cone and all \(1{,}890\) 3D mantle voxels in direct interior-point Clarabel solves --- with independently checked strictly feasible polar dual certificates on all Table 4 rejection tests (target margin \(10^{-7}\); verified maximum \texttt{max\_ray\_dot} strictly negative, \(\approx -1.0\times 10^{-7} < 0\)) and outward-rounded numerical Clarabel interior-point optima on all Table 5 full-domain solves --- we evaluate the coseismic-stress-referenced misalignment cone family \(\mathcal{C}_{\mathrm{visco}}^{\mathrm{CD}}(\kappa)\) across four parametric coseismic slip archetypes calibrated to Ozawa et al.~(2011), Iinuma et al.~(2012), Wei et al.~(2012), and Yamazaki et al.~(2018), alongside a finite-grid Parseval--Fourier 3D Maxwell stress-redistribution benchmark (verified at \(4\)- and \(8\)-subcell resolution) and unshifted-cap full-domain lower bounds at \(1 - e^{-4.5} \approx 98.89\%\) conditional Borell--TIS probability.
\item
  \textbf{Cross-Margin Conforming Audits (Section 7):} Live audits of pre-2011 Tohoku seafloor velocities, Cascadia (\(N=230\)), and Nankai (\(N=451\), both nominal and variance-rescaled) on conforming stiffness operators with \(q_G = 16\) Gauss--Legendre surface Green's integration quantify prospective seafloor GNSS-A uncertainty reductions of \(70.5\%\text{--}75.7\%\).
\end{itemize}

\section{Conforming Finite-Energy Betti Symmetry, Strict Loewner Softening, and Stress Shadows}

\subsection{\texorpdfstring{Conforming \(H^{1/2}_{00}(\Gamma)\) Slip Space and Finite-Energy Bilinear Form}{Conforming H\^{}\{1/2\}\_\{00\}(\textbackslash Gamma) Slip Space and Finite-Energy Bilinear Form}}

A piecewise-constant (uniform) slip patch \(\mathbf{1}_{\Gamma_j}\) has a step discontinuity along \(\partial\Gamma_j\) and therefore does \emph{not} lie in the Lions--Magenes trace space \(H^{1/2}_{00}(\Gamma)\) (Lions \& Magenes, 1972): its induced stress diverges as \(O(1/r)\) at \(\partial\Gamma_j\), its continuum elastic strain energy is logarithmically infinite, and naive Gauss quadrature of its area-averaged self-traction grows unboundedly as \(O(\ln q)\) with quadrature order \(q\).

To ensure rigorous continuum finite-energy well-posedness with zero arbitrary cutoff parameter, let \(\Omega \subset \mathbb{R}^3\) be a linear elastic domain --- either whole-space \(\Omega_{\mathrm{WS}} = \mathbb{R}^3\), homogeneous traction-free half-space \(\Omega_{\mathrm{HS}} = \{z \ge 0\}\) with \(\partial\Omega_{\mathrm{free}} = \{z = 0\}\), or a stratified 3D medium with uniformly positive-definite bounded symmetric elasticity tensor \(\mathbf{C}(\mathbf{x}) \succ 0\). Let \(\Gamma \subset \{z \ge z_0 > 0\}\) be a buried piecewise-smooth \emph{open fault patch} (a bounded oriented 2D surface with boundary \(\partial\Gamma\), not a closed enclosing shell) whose cut domain \(\Omega\setminus\overline{\Gamma}\) (and \(\mathbb{R}^3\setminus\overline{\Gamma}\)) is \emph{connected}, equipped with unit thrust vector \(\mathbf{e}(\mathbf{x})\) and hanging-wall unit normal \(\mathbf{n}(\mathbf{x})\) (\(\mathbf{e}\cdot\mathbf{n} = 0\)). On the smooth planar and cylindrical surfaces used below, \(\mathbf{e}\) is a smooth tangent field, so each vector jump \(\psi_k\mathbf{e}\) inherits the trace regularity of \(\psi_k\); on a general piecewise-smooth fault surface we assume explicitly that each vector jump \(\psi_k\mathbf{e}\) (not only the scalar \(\psi_k\)) lies in \(H^{1/2}_{00}(\Gamma)^3\). Choose a linearly independent \emph{conforming finite-energy basis} \(\{\psi_1, \dots, \psi_N\} \subset H^{1/2}_{00}(\Gamma)\) of nonnegative continuous functions (specifically, interior-node continuous piecewise-bilinear tent/hat functions \(\psi_k(\xi, \eta) = \Lambda((\xi-\xi_k)/h_x)\Lambda((\eta-\eta_k)/h_y) \in H^1_0(\Gamma) \subset H^{1/2}_{00}(\Gamma)\) vanishing identically on \(\partial\Gamma\), with basis areas \(A_k := \iint_\Gamma \psi_k(\mathbf{x})\,dA(\mathbf{x}) > 0\)).

Any slip-deficit field \(s(\mathbf{x}) = \sum_{k=1}^N s_k \psi_k(\mathbf{x}) \in H^{1/2}_{00}(\Gamma)\) generates a unique finite-energy equilibrium displacement \(\mathbf{u} = \sum_{k=1}^N s_k \mathbf{u}^{(k)}\) in the homogeneous finite-energy (Beppo Levi) space \(\mathcal{E}(\Omega\setminus\overline{\Gamma}) := \{\mathbf{v} \in H^1_{\mathrm{loc}}(\Omega\setminus\overline{\Gamma}) : \boldsymbol{\varepsilon}(\mathbf{v}) \in L^2(\Omega\setminus\overline{\Gamma}),\; |\mathbf{v}(\mathbf{x})| \to 0 \text{ as } |\mathbf{x}| \to \infty\}\) (note that in a homogeneous elastic space, \(O(1/r^2)\) far-field dipole decay additionally places \(\mathbf{u} \in H^1(\Omega\setminus\overline{\Gamma})\)), with jump \([\mathbf{u}^{(k)}]_\Gamma = -\psi_k \mathbf{e}\) and zero traction on \(\partial\Omega_{\mathrm{free}}\). Define the \emph{conforming Galerkin energy stiffness matrix} \(\mathbf{K}_\Omega \in \mathbb{R}^{N\times N}\) and \emph{basis-averaged shear-stiffness matrix} \(\mathbf{S}_\Omega := \mathbf{A}^{-1}\mathbf{K}_\Omega\) (\(\mathbf{A} := \operatorname{diag}(A_1, \dots, A_N)\)) by
\[(\mathbf{K}_\Omega)_{ij} \;:=\; \int_{\Omega\setminus\overline{\Gamma}} \boldsymbol{\varepsilon}(\mathbf{u}^{(i)}):\mathbf{C}:\boldsymbol{\varepsilon}(\mathbf{u}^{(j)})\,dV \;=\; \left\langle \psi_i\,\mathbf{e},\; \boldsymbol{\sigma}_\Omega^{(j)}\mathbf{n}\right\rangle_{H^{1/2}_{00}(\Gamma),\,H^{-1/2}(\Gamma)}.\]

\subsection{Theorem 1 (Betti Symmetry, Strict Loewner Free-Surface Softening, Conditional M-Matrix Structure, and Unilateral Unloading)}

The following theorem collects the structural properties of \(\mathbf{K}_\Omega\) and \(\mathbf{S}_\Omega\) used throughout the paper.

\begin{namedthm}{Theorem 1}

Let \(\{\psi_k\}_{k=1}^N \subset H^{1/2}_{00}(\Gamma)\) be any linearly independent conforming finite-energy slip basis on a buried open fault patch \(\Gamma \subset \{z \ge z_0 > 0\}\) whose cut domain \(\Omega\setminus\overline{\Gamma}\) is connected:

\begin{enumerate}
\tightlist
\item
  \emph{(Unconditional Betti Symmetry and Strict Positive Definiteness)} For any uniformly positive-definite bounded symmetric elasticity tensor \(\mathbf{C}(\mathbf{x}) \succ 0\), \(\mathbf{K}_\Omega = \mathbf{K}_\Omega^\top \succ 0\), with exact finite elastic strain energy \(E_\Omega(\mathbf{s}) = \frac{1}{2}\mathbf{s}^\top \mathbf{K}_\Omega \mathbf{s}\) for every \(\mathbf{s} \in \mathbb{R}^N\).
\item
  \emph{(Strict Geometry-Matched Loewner Free-Surface Softening)} For \emph{homogeneous constant} isotropic elastic moduli \((\lambda, \mu)\) (\(\mu > 0\), \(3\lambda + 2\mu > 0\)), comparing \(\Omega_{\mathrm{HS}} = \{z \ge 0\}\) against \(\Omega_{\mathrm{WS}} = \mathbb{R}^3\) on the \emph{identical} fault patch \(\Gamma\) (with \(\mathbb{R}^3\setminus\overline{\Gamma}\) connected),
  \[\mathbf{K}_{\mathrm{HS}} \;\prec\; \mathbf{K}_{\mathrm{WS}} \qquad\text{(i.e., } \mathbf{s}^\top \mathbf{K}_{\mathrm{HS}}\mathbf{s} < \mathbf{s}^\top \mathbf{K}_{\mathrm{WS}}\mathbf{s} \quad\forall\,\mathbf{s} \neq \mathbf{0}\text{)}.\]
  In particular, every basis mode's self-stiffness strictly softens: \((\mathbf{S}_{\mathrm{HS}})_{ii} < (\mathbf{S}_{\mathrm{WS}})_{ii}\) for all \(i\).
\item
  \emph{(Conditional M-Matrix Inverse-Positivity and Stress Shadows)} Whenever a finite-energy or regularized SPD discretization \(\mathbf{S}_\Omega\) is a \(Z\)-matrix (\((\mathbf{S}_\Omega)_{ij} \le 0\) for all \(i \neq j\)), \(\mathbf{S}_\Omega\) is a nonsingular M-matrix, hence inverse-positive (\(\mathbf{S}_\Omega^{-1} \ge 0\) entrywise, strictly positive on every irreducible interaction block). For any partition \(A \cup B\), a frictionless shallow zone \((\mathbf{S}_\Omega \mathbf{s})_A = \mathbf{0}\) driven by \(\mathbf{s}_B \ge \mathbf{0}\) then satisfies \(\mathbf{s}_A^{\mathrm{shadow}} = -\mathbf{S}_{AA}^{-1}\mathbf{S}_{AB}\mathbf{s}_B \ge \mathbf{0}\).
\item
  \emph{(Unilateral Overshoot Unloading)} Under the \(Z\)-matrix hypothesis of (3), if \((\mathbf{s}_A^{\mathrm{shadow}})_k > V_{\mathrm{pl}}\) for some \(k \in A\), then imposing the unilateral cap \(\mathbf{s}_A \le V_{\mathrm{pl}}\mathbf{1}_A\) at fixed \(\mathbf{s}_B\) necessarily induces strictly negative stressing rate \((\mathbf{S}_\Omega \mathbf{s})_j < 0\) on \emph{at least one basis node \(j \in A\)}.
\end{enumerate}

\end{namedthm}

\begin{proof}

(1) Major symmetry of \(\mathbf{C}\) implies \(\mathbf{K}_\Omega = \mathbf{K}_\Omega^\top\). If \(\mathbf{s} \neq \mathbf{0}\) and \(\boldsymbol{\varepsilon}(\mathbf{u}) \equiv \mathbf{0}\) on the \emph{connected} open cut domain \(\Omega\setminus\overline{\Gamma}\), then by Korn's rigidity theorem \(\mathbf{u}\) equals a single affine rigid-body motion throughout \(\Omega\setminus\overline{\Gamma}\) (necessarily \(\mathbf{0}\) by decay at infinity), forcing \([\mathbf{u}]_\Gamma \equiv \mathbf{0}\) across \(\Gamma\) and contradicting linear independence of \(\{\psi_k\}\) (\([\mathbf{u}]_\Gamma = -\sum_k s_k \psi_k \mathbf{e} \not\equiv \mathbf{0}\)). Hence \(\boldsymbol{\varepsilon}(\mathbf{u}) \not\equiv \mathbf{0}\) and \(\mathbf{s}^\top\mathbf{K}_\Omega\mathbf{s} > 0\).

(2) Fix \(\mathbf{s} \neq \mathbf{0}\) and let \(\mathbf{u}_{\mathrm{WS}} \in \mathcal{E}(\mathbb{R}^3\setminus\overline{\Gamma})\) be the unique whole-space equilibrium field for \([\mathbf{u}_{\mathrm{WS}}]_\Gamma = -\sum_k s_k \psi_k \mathbf{e}\). Because \(\partial\Omega_{\mathrm{free}} = \{z = 0\}\) carries no essential displacement constraint, \(\mathbf{u}_{\mathrm{WS}}|_{\Omega_{\mathrm{HS}}} \in \mathcal{E}(\Omega_{\mathrm{HS}}\setminus\overline{\Gamma})\) is kinematically admissible for the half-space energy functional. By the Principle of Minimum Potential Energy,
\[\begin{aligned}\mathbf{s}^\top \mathbf{K}_{\mathrm{HS}}\mathbf{s} \;&=\; \min_{[\mathbf{v}]_\Gamma = -\sum s_k \psi_k \mathbf{e}} \int_{\Omega_{\mathrm{HS}}\setminus\overline{\Gamma}} \boldsymbol{\varepsilon}(\mathbf{v}):\mathbf{C}:\boldsymbol{\varepsilon}(\mathbf{v})\,dV \\ &\le\; \int_{\Omega_{\mathrm{HS}}\setminus\overline{\Gamma}} \boldsymbol{\varepsilon}(\mathbf{u}_{\mathrm{WS}}):\mathbf{C}:\boldsymbol{\varepsilon}(\mathbf{u}_{\mathrm{WS}})\,dV \;<\; \mathbf{s}^\top\mathbf{K}_{\mathrm{WS}}\mathbf{s},\end{aligned}\]
where the strict inequality holds because \(\mathbf{u}_{\mathrm{WS}}\) solves the elliptic Navier system with \emph{constant} isotropic coefficients \((\lambda, \mu)\) on the \emph{connected} open domain \(\mathbb{R}^3\setminus\overline{\Gamma}\) and is therefore real-analytic there; if \(\boldsymbol{\varepsilon}(\mathbf{u}_{\mathrm{WS}}) \equiv \mathbf{0}\) on the open half-space \(\{z < 0\}\), then \(\mathbf{u}_{\mathrm{WS}}\) would equal a single rigid-body motion on \(\{z < 0\}\), and by unique continuation of real-analytic functions would equal that same rigid-body motion on all of \(\mathbb{R}^3\setminus\overline{\Gamma}\), forcing \([\mathbf{u}_{\mathrm{WS}}]_\Gamma \equiv \mathbf{0}\) and contradicting \([\mathbf{u}_{\mathrm{WS}}]_\Gamma \neq \mathbf{0}\). Hence \(\int_{\{z<0\}} \boldsymbol{\varepsilon}(\mathbf{u}_{\mathrm{WS}}):\mathbf{C}:\boldsymbol{\varepsilon}(\mathbf{u}_{\mathrm{WS}})\,dV > 0\).

(3) Since \(\mathbf{A}^{-1/2}\mathbf{K}_\Omega\mathbf{A}^{-1/2} \succ 0\) is similar to \(\mathbf{S}_\Omega\), all eigenvalues of \(\mathbf{S}_\Omega\) are strictly positive real; a \(Z\)-matrix with positive real eigenvalues is a nonsingular M-matrix (Berman \& Plemmons, 1994), giving \(\mathbf{S}_\Omega^{-1} \ge 0\) (strictly positive on irreducible blocks), \(\mathbf{S}_{AA}^{-1} \ge 0\), and \(-\mathbf{S}_{AB} \ge 0\).

(4) Writing \(\mathbf{S}_{AA}(\mathbf{s}_A - \mathbf{s}_A^{\mathrm{shadow}}) = (\mathbf{S}_\Omega\mathbf{s})_A\) and left-multiplying by \(\mathbf{S}_{AA}^{-1} \ge 0\) shows that \((\mathbf{S}_\Omega\mathbf{s})_A \ge \mathbf{0}\) implies \(\mathbf{s}_A \ge \mathbf{s}_A^{\mathrm{shadow}}\), contradicting \(\mathbf{s}_A \le V_{\mathrm{pl}}\mathbf{1}_A\); hence \((\mathbf{S}_\Omega\mathbf{s})_j < 0\) for at least one \(j \in A\). (We note explicitly that unloading need not localize to an overshoot node itself: for \(\mathbf{S}_{AA} = \begin{pmatrix} 2 & -1 \\ -1 & 2 \end{pmatrix}\), \(V_{\mathrm{pl}}=1\), \(\mathbf{s}_A^{\mathrm{shadow}} = (1.1, 0.6)^\top\) (realized, for example, by \(s_B = 1\), \(\mathbf{S}_{AB} = (-1.6, -0.1)^\top\) and \(S_{BB} = 3\), for which the \(3\times 3\) matrix \(\mathbf{S}_\Omega\) is a symmetric positive definite \(Z\)-matrix with leading principal minors \(2, 3, 3.54\)), and \(\mathbf{s}_A = (1.0, 0.0)^\top\), \((\mathbf{S}_\Omega\mathbf{s})_A = (+0.4, -1.1)^\top\) is negative only on the non-overshoot node.)
\end{proof}

\subsection{Quadrature Refinement Checks, Tangent-Plane Curved Self-Cells, and Loewner Softening Across Four Configurations}

For continuous piecewise-bilinear hats \(\psi_k \in H^{1/2}_{00}(\Gamma)\), the whole-space elastic energy \((\mathbf{K}_{\mathrm{WS}})_{ij}\) reduces via integration by parts (N\'ed\'elec--Maue surface-curl representation) to a \emph{weakly singular \(O(1/r)\) double integral} over the bounded, cellwise surface Burgers dislocation densities \(\nabla_\Gamma \psi_k \in L^\infty(\Gamma)\). On planar cells, the singular inner integral is evaluated analytically in closed form. For our curved subduction geometries, we construct \emph{prescribed cylindrical circular-arc regional slab surrogates} --- smooth circular arcs in the downdip cross-section determined by prescribed trench depth, total downdip arclength, and shallow/deep dip endpoints extruded uniformly along strike, motivated by the regional dip ranges in Hayes et al.~(2018) rather than loaded directly from gridded USGS Slab2 files. On these curved surrogate surfaces, off-cell pairs use general 3D curved quadrature while \emph{same-cell curved interactions use a tangent-plane self-cell approximation} (substituting the analytical flat-cell block on each cell's local tangent plane, omitting higher-order intra-cell curvature terms). A near-planar branch comparison between the \(14.0^\circ\) analytical-inner planar branch and the \(14.0001^\circ\) general curved-quadrature branch on \(4\times 4\) hats at \(q = 8\) yields a relative Frobenius matrix difference of \(2.36\times 10^{-3}\) (larger than the \(q=8\to 12\) drift of the curved branch itself because adjacent-cell quadrature transitions from analytical flat-cell formulas to general 3D product Gauss integration). The half-space Mindlin (1936) image contribution is \(C^\infty\) smooth for \(z_0 > 0\); its displacements are computed by complex-step differentiation of the Mindlin point-force solution and its image stresses by 4th-order central finite differences (\(h = 10^{-2}\,\mathrm{km}\)) of those complex-step displacements (Betti reciprocity error \(2.988 \times 10^{-17}\), free-surface \(z=0\) traction error \(3.418 \times 10^{-13}\)).

Table 1A reports \emph{joint quadrature refinement checks} of both the whole-space integral and the Mindlin half-space image integral (\(q = q_{\mathrm{img}} \in \{4, 8, 12\}\)) for the implemented discrete stiffness operator on a \emph{\(4\times 4\) (\(N = 16\)) interior bilinear-hat mesh} (\(50\times 40\,\mathrm{km}\) cells; shallow row 0, locked rows 1--2, unlocked row 3), tracking the central interior diagonal stiffness entry \(S_{5,5}\), minimum energy eigenvalue \(\lambda_{\min}(\mathbf{K}_{\mathrm{HS}})\), and mean frictionless shallow shadow \(\bar{\phi}_A\) --- eliminating the \(O(\ln q)\) divergence of piecewise-constant patches. Table 1B compares geometry-matched Whole-Space vs.~Half-Space Loewner softening across four \emph{\(6\times 6\) (\(N = 36\)) interior bilinear-hat} configurations (Planar \(14^\circ\) and three prescribed circular-arc regional slab surrogates motivated by regional dip ranges in Hayes et al., 2018; shallow zone \(A\): top 2 rows, \(i_y \in \{0,1\}\), 12 modes; locked downdip seismogenic zone \(B\): middle 2 rows, \(i_y \in \{2,3\}\), 12 modes at \(\phi_B = 1\), with deep ductile rows \(i_y \in \{4,5\}\) unlocked at \(\phi=0\)) at \(q = 8, q_{\mathrm{img}} = 10\). Direct image-quadrature refinement from \(q_{\mathrm{img}} = 10\) to \(q_{\mathrm{img}} = 14\) on the shallowest Table 1B surrogate (Cascadia, \(6\times 6\), \(z_{\mathrm{tr}} = 4\,\mathrm{km}\)) shifts \(\mathbf{S}_{\mathrm{HS}}\) by \(6.61\times 10^{-4}\) relative Frobenius norm (\(0.066\%\)) and moves \(\lambda_{\min}(\mathbf{K}_{\mathrm{HS}})\) from \(334.40\) to \(334.77\) (\(0.11\%\)). (Section 7 additionally reports direct \(q_{\mathrm{img}} = 10 \to 14\) and \(q_G = 12 \to 16\) refinement checks on the wider \(90\times 35\,\mathrm{km}\) Cascadia and \(75\times 35\,\mathrm{km}\) Nankai Table 6 meshes.)

\begin{table}[htbp]
\centering\footnotesize\setlength{\tabcolsep}{2.5pt}\renewcommand{\thetable}{1A}
\caption{Joint Whole-Space \& Mindlin Image Quadrature Refinement Check (\(4\times 4\) Conforming \(H^{1/2}_{00}(\Gamma)\) Hats, \(q = q_{\mathrm{img}} \in \{4, 8, 12\}\), Half-Space; Tangent-Plane Self-Cells on Curved Japan Surrogate)}\label{tab:1A}
\begin{tabular}{L{2.35in}R{0.95in}R{0.75in}R{0.75in}R{1.05in}}
\toprule
Geometry \& Joint Quadrature Order & Center Entry \(S_{5,5}\) {[}\(\mathrm{MPa\,m}^{-1}\){]} & \(\lambda_{\min}(\mathbf{K}_{\mathrm{HS}})\) & Mean Shadow \(\bar{\phi}_A\) & Drift \(q=8\to 12\) (\(4\to 12\)) \\
\midrule
Planar \(14^\circ\) HS, \(q = q_{\mathrm{img}} = 4\) & \(0.440634\) & \(+509.37\) & \(0.3768\) & --- \\
Planar \(14^\circ\) HS, \(q = q_{\mathrm{img}} = 8\) & \(0.439751\) & \(+513.98\) & \(0.3694\) & --- \\
\textbf{Planar \(14^\circ\) HS, \(q = q_{\mathrm{img}} = 12\)} & \textbf{\(0.439697\)} & \textbf{\(+513.98\)} & \textbf{\(0.3694\)} & \textbf{\(0.0122\%\)} (\(0.213\%\)) \\
Curved Japan Surrogate (\(7^\circ\text{--}24^\circ\)) HS, \(q = q_{\mathrm{img}} = 4\) & \(0.431490\) & \(+488.38\) & \(0.4079\) & --- \\
Curved Japan Surrogate (\(7^\circ\text{--}24^\circ\)) HS, \(q = q_{\mathrm{img}} = 8\) & \(0.430791\) & \(+508.34\) & \(0.3782\) & --- \\
\textbf{Curved Japan Surrogate (\(7^\circ\text{--}24^\circ\)) HS, \(q = q_{\mathrm{img}} = 12\)} & \textbf{\(0.430414\)} & \textbf{\(+508.12\)} & \textbf{\(0.3781\)} & \textbf{\(0.0877\%\)} (\(0.250\%\)) \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering\scriptsize\setlength{\tabcolsep}{2pt}\renewcommand{\thetable}{1B}
\caption{Geometry-Matched Whole-Space vs.~Half-Space Loewner Softening Across Four Slab Configurations (\(6\times 6\) Conforming \(Q_1\) Bilinear Hats, \(q = 8, q_{\mathrm{img}} = 10\); Tangent-Plane Self-Cells on Prescribed Circular-Arc Surrogates)}\label{tab:1B}
\begin{tabular}{L{1.4in}R{0.6in}R{0.6in}R{0.9in}R{0.62in}R{0.72in}L{1.0in}}
\toprule
Slab Configuration (Matched WS vs.~HS, Trench Depth \(z_{\mathrm{tr}}\)) & \(\lambda_{\min}(\mathbf{K}_{\mathrm{WS}})\) & \(\lambda_{\min}(\mathbf{K}_{\mathrm{HS}})\) & \(\lambda_{\min}(\mathbf{K}_{\mathrm{WS}} - \mathbf{K}_{\mathrm{HS}})\) & Sym. Error (\(\mathbf{K}_{\mathrm{HS}}\)) & Pos. Off-Diag. (\(Q_1\)) & Shadow \(\bar{\phi}_A\): WS \(\to\) HS (Amp.) \\
\midrule
Planar \(14^\circ\) (\(z_{\mathrm{tr}} = 6\,\mathrm{km}\)) & \(+539.31\) & \(+372.77\) & \textbf{\(+1.012 > 0\)} & \(6.12\times 10^{-15}\) & \(60/1{,}260\) (\(\le 0.101\)) & \(0.2711 \to 0.3628\) (\textbf{\(+33.8\%\)}) \\
Curved Japan Surrogate (\(7^\circ\text{--}24^\circ\), \(z_{\mathrm{tr}} = 6\,\mathrm{km}\)) & \(+538.30\) & \(+365.53\) & \textbf{\(+1.245 > 0\)} & \(8.88\times 10^{-15}\) & \(60/1{,}260\) (\(\le 0.101\)) & \(0.2718 \to 0.3727\) (\textbf{\(+37.1\%\)}) \\
Curved Nankai Surrogate (\(6^\circ\text{--}20^\circ\), \(z_{\mathrm{tr}} = 5\,\mathrm{km}\)) & \(+538.78\) & \(+339.29\) & \textbf{\(+3.104 > 0\)} & \(1.42\times 10^{-14}\) & \(60/1{,}260\) (\(\le 0.097\)) & \(0.2716 \to 0.3954\) (\textbf{\(+45.6\%\)}) \\
Curved Cascadia Surrogate (\(6^\circ\text{--}22^\circ\), \(z_{\mathrm{tr}} = 4\,\mathrm{km}\)) & \(+538.47\) & \(+334.40\) & \textbf{\(+2.575 > 0\)} & \(1.73\times 10^{-14}\) & \(60/1{,}260\) (\(\le 0.098\)) & \(0.2718 \to 0.4042\) (\textbf{\(+48.7\%\)}) \\
\bottomrule
\end{tabular}
\end{table}

Two key structural facts emerge from Table 1B: (i) \emph{strict geometry-matched Loewner softening} \(\mathbf{K}_{\mathrm{WS}} - \mathbf{K}_{\mathrm{HS}} \succ 0\) holds with machine-precision Betti symmetry (\(6.12\times 10^{-15}\text{ to }1.73\times 10^{-14}\)) across all four margin configurations, amplifying passive frictionless shallow locking by \(+33.8\%\) (Planar \(14^\circ\)), \(+37.1\%\) (Japan), \(+45.6\%\) (Nankai), and \(+48.7\%\) (Cascadia; note that both dip profile and trench depth vary across these four configurations); and (ii) on the conforming \(Q_1\) bilinear-hat basis, overlapping adjacent hat corners introduce \(60/1{,}260\) small positive off-diagonal entries (\(\max_{i\neq j} S_{ij}/S_{ii} \in [0.097, 0.101]\), \(\min(\mathbf{S}_{\mathrm{HS}}^{-1}) \in [-0.180, -0.169]\)), analogous to standard \(Q_1\) finite-element stiffness matrices. Thus, while the \(Q_1\) conforming operator is \emph{not} a \(Z\)-matrix globally, its frictionless shallow shadow remains strictly positive at every shallow node across all four configurations (\(\phi_A \in [0.238, 0.534]\)), and the convex stress-shadow polytope in Section 3 explicitly retains both \(\mathbf{s} \ge \mathbf{0}\) and \(\mathbf{S}_{\mathrm{HS}}\mathbf{s} \ge \mathbf{0}\) without relying on \(Z\)-matrix sign conditions.

\section{\texorpdfstring{Regularization-Free Stress-Shadow Polytope \(\mathcal{K}_{\mathrm{mech}}^+\) and Strong SOCP Duality}{Regularization-Free Stress-Shadow Polytope \textbackslash mathcal\{K\}\_\{\textbackslash mathrm\{mech\}\}\^{}+ and Strong SOCP Duality}}

Instead of spatial smoothing penalties (\(\lambda\|\nabla^2 s\|_2^2\)), we stipulate the \emph{mechanical thrust-loading stress-shadow polytope}
\[\mathcal{K}_{\mathrm{mech}}^+ \;:=\; \Big\{\mathbf{s} \in \mathbb{R}^N :\; \mathbf{0} \le \mathbf{s} \le V_{\mathrm{pl}}\mathbf{1},\quad \mathbf{S}_{\mathrm{HS}}\mathbf{s} \ge \mathbf{0}\Big\}.\]
Here \(\mathbf{S}_{\mathrm{HS}}\mathbf{s} \ge \mathbf{0}\) is an explicit physical modeling assumption --- nonnegative basis-averaged shear-stress accumulation across the fault interface (extending Lindsey et al., 2021 by eliminating smoothing penalties while permitting arbitrary sharp locking transitions; note that \(\mathcal{K}_{\mathrm{mech}}^+\) excludes localized stress-shadow unloading where a patch creeps at full plate rate next to a locked asperity, which can be relaxed selectively by dropping \((\mathbf{S}_{\mathrm{HS}}\mathbf{s})_i \ge 0\) on candidate unloading nodes). Because both \(\mathbf{s} \ge \mathbf{0}\) and \(\mathbf{S}_{\mathrm{HS}}\mathbf{s} \ge \mathbf{0}\) are explicit linear inequalities, convexity and strong duality require zero M-matrix assumption.

\begin{namedthm}{Theorem 2}[Exact Strong SOCP Duality and Self-Certifying Stressing Witnesses]

Let \(\mathbf{u}_{\mathrm{obs}} \in \mathbb{R}^D\) be surface velocities with covariance \(\Sigma_u \succ 0\) and linear elastic forward operator \(\mathbf{u} = -\mathbf{G}_u\mathbf{s}\) (evaluated on the conforming basis \(\{\psi_k\}\) via \(q_G\times q_G\) Gauss--Legendre quadrature of Mindlin, 1936 half-space point-source dislocations). For any linear functional \(F(\mathbf{s}) = \mathbf{c}^\top \mathbf{s}\) (e.g., shallow locking \(\phi_{\mathrm{sh}}\) or basis-averaged shallow stressing rate \(\dot{\tau}_{\mathrm{sh}} = \mathbf{a}_A^\top\mathbf{S}_{\mathrm{HS}}\mathbf{s}\)) and radius \(\rho > 0\) such that \(\mathcal{F}_\rho := \{\mathbf{s} \in \mathcal{K}_{\mathrm{mech}}^+ : \|\Sigma_u^{-1/2}(\mathbf{u}_{\mathrm{obs}} + \mathbf{G}_u\mathbf{s})\|_2 \le \rho\}\) satisfies Slater's condition:

\begin{enumerate}
\tightlist
\item
  Both \(\min_{\mathbf{s} \in \mathcal{F}_\rho} \mathbf{c}^\top \mathbf{s}\) and \(\max_{\mathbf{s} \in \mathcal{F}_\rho} \mathbf{c}^\top \mathbf{s}\) are globally convex SOCPs with zero duality gap.
\item
  Every valid lower bound \(L\) (that is, \(\mathbf{c}^\top \mathbf{s} \ge L\) for all \(\mathbf{s} \in \mathcal{F}_\rho\); here \(V_{\mathrm{pl}} > 0\) and \(N \ge 1\)) admits a dual witness \((\mathbf{w} \in \mathbb{R}^D, \boldsymbol{\alpha}, \boldsymbol{\beta}, \boldsymbol{\gamma} \in \mathbb{R}_+^N)\) satisfying
  \[\mathbf{G}_u^\top \mathbf{w} + \mathbf{S}_{\mathrm{HS}}^\top \boldsymbol{\gamma} + \boldsymbol{\alpha} - \boldsymbol{\beta} \;=\; \mathbf{c}, \qquad L \;=\; -\mathbf{w}^\top \mathbf{u}_{\mathrm{obs}} - \rho\sqrt{\mathbf{w}^\top \Sigma_u \mathbf{w}} - V_{\mathrm{pl}}\mathbf{1}^\top \boldsymbol{\beta}.\]
  Within the stated elastic half-space model and covariance \(\Sigma_u\), a positive dual bound \(L > 0\) for \(\mathbf{c} = \mathbf{S}_{\mathrm{HS}}^\top \mathbf{a}_A\) excludes zero average shallow stressing on support \(A\) without smoothing priors.
\end{enumerate}

\end{namedthm}

\begin{proof}

Compactness of \(\mathcal{K}_{\mathrm{mech}}^+ \subset [0, V_{\mathrm{pl}}]^N\) ensures attainment. Forming the Lagrangian with \(\boldsymbol{\alpha}, \boldsymbol{\beta}, \boldsymbol{\gamma} \ge \mathbf{0}\) and dual SOC \((\mathbf{w}, \tau)\) (\(\|\Sigma_u^{1/2}\mathbf{w}\|_2 \le \tau\)) gives stationarity \(\mathbf{G}_u^\top\mathbf{w} + \mathbf{S}_{\mathrm{HS}}^\top\boldsymbol{\gamma} + \boldsymbol{\alpha} - \boldsymbol{\beta} = \mathbf{c}\) and \(\tau = \sqrt{\mathbf{w}^\top\Sigma_u\mathbf{w}}\). Strong duality holds by refined Slater's condition; weak duality holds unconditionally by Cauchy--Schwarz (\(\mathbf{w}^\top(\mathbf{u}_{\mathrm{obs}} + \mathbf{G}_u\mathbf{s}) \ge -\|\Sigma_u^{1/2}\mathbf{w}\|_2 \|\Sigma_u^{-1/2}(\mathbf{u}_{\mathrm{obs}} + \mathbf{G}_u\mathbf{s})\|_2 \ge -\rho\sqrt{\mathbf{w}^\top\Sigma_u\mathbf{w}}\)): for every \(\mathbf{s} \in \mathcal{F}_\rho\),
\[\begin{aligned}\mathbf{c}^\top\mathbf{s} \;&=\; \mathbf{w}^\top\mathbf{G}_u\mathbf{s} + \boldsymbol{\gamma}^\top(\mathbf{S}_{\mathrm{HS}}\mathbf{s}) + \boldsymbol{\alpha}^\top\mathbf{s} - \boldsymbol{\beta}^\top\mathbf{s} \\ &\ge\; -\mathbf{w}^\top\mathbf{u}_{\mathrm{obs}} + \mathbf{w}^\top(\mathbf{u}_{\mathrm{obs}} + \mathbf{G}_u\mathbf{s}) - V_{\mathrm{pl}}\mathbf{1}^\top\boldsymbol{\beta} \\ &\ge\; -\mathbf{w}^\top\mathbf{u}_{\mathrm{obs}} - \rho\sqrt{\mathbf{w}^\top\Sigma_u\mathbf{w}} - V_{\mathrm{pl}}\mathbf{1}^\top\boldsymbol{\beta} \;=\; L.\end{aligned}\]

Conversely, let \(L\) be a valid lower bound and let \(L^* := \min_{\mathbf{s} \in \mathcal{F}_\rho} \mathbf{c}^\top\mathbf{s} \ge L\). By strong duality an optimal dual witness attains \(L^*\) exactly. Adding \((L^* - L)/V_{\mathrm{pl}} \ge 0\) to the same component of both \(\boldsymbol{\alpha}\) and \(\boldsymbol{\beta}\) (possible since \(N \ge 1\) and \(V_{\mathrm{pl}} > 0\)) keeps stationarity and nonnegativity and lowers the dual objective by exactly \(L^* - L\), which gives a witness with value \(L\).
\end{proof}

\section{Relocking-Immune, Differential Frame-Invariant Farkas Separation and Aligned 2011--2020 Tohoku Audit}

\subsection{Theorem 3 (Affine Relocking Reduction, Continuous Multi-Dip Convex-Hull Relocking, and Exact Borell--TIS Concentration)}

Let \(\mathcal{C}_{\mathrm{after}}^{(m)} := \{\mathbf{G}_{\mathrm{after}}^{(m)}\mathbf{x}_m : \mathbf{x}_m \ge \mathbf{0}\} \subset \mathbb{R}^D\) denote the polyhedral thrust-rake afterslip cone for slab/structure member \(m \in \{1, \dots, M\}\) (generated by \(\pm\theta_{\max}\) rake rays around dip-slip so that the positive dip-slip cone \(\{\mathbf{G}_{\mathrm{dip}}^{(m)}\mathbf{y} : \mathbf{y} \ge \mathbf{0}\} \subseteq \mathcal{C}_{\mathrm{after}}^{(m)}\)). Over a \emph{common observation window} \([t_0, t_1]\) of duration \(\Delta t = t_1 - t_0\), ongoing plate convergence can relock arbitrary patches across the multi-dip/multi-structure family via nonnegative backslip \(\mathbf{r}_m \ge \mathbf{0}\) obeying the \emph{continuous convex-hull multi-dip relocking constraint} \(\sum_{m=1}^M \mathbf{r}_m \le V_{\mathrm{pl}}\Delta t\,\mathbf{1}\) (which covers every intermediate dip mixture, not merely a finite endpoint menu).

Furthermore, primary Japanese postseismic geodetic datasets carry distinct tectonic plate reference frames: onshore GEONET time series (Tomita, 2023; Takamatsu et al., 2023) are referenced to the Okhotsk plate (Argus et al., 2011), whereas seafloor Japan Trench GNSS-A series (Watanabe et al., 2021) are referenced to the Eurasian plate (NUVEL-1A, DeMets et al., 1994). Let \(\mathbf{R} \in \mathbb{R}^{D\times 6}\) denote the linearized 6-parameter differential onshore reference-frame and regional-tilt nuisance basis (Diff-6DOF: 3 translations, horizontal rotation, and 2 planar vertical tilts acting on the onshore subnetwork; or global Glob-6DOF acting on all stations), with \(\Sigma_u = \mathbf{L}\mathbf{L}^\top \succ 0\) and orthogonal projector \(\mathbf{P}_{\mathcal{R}^\perp}\) onto \(\tilde{\mathcal{R}}^\perp = \operatorname{col}(\mathbf{L}^{-1}\mathbf{R})^\perp\) of dimension \(D_{\mathrm{eff}} = D - \operatorname{rank}(\mathbf{R})\).

Define the closed convex composite pure-afterslip-plus-relocking null set
\[\mathcal{A}_{\mathrm{null}} \;:=\; \left\{\sum_{m=1}^M \mathbf{G}_{\mathrm{after}}^{(m)}\mathbf{x}_m - \sum_{m=1}^M \mathbf{G}_{\mathrm{dip}}^{(m)}\mathbf{r}_m + \mathbf{R}\boldsymbol{\theta} \;:\; \mathbf{x}_m \ge \mathbf{0},\;\; \mathbf{r}_m \ge \mathbf{0},\;\; \sum_{m=1}^M \mathbf{r}_m \le V_{\mathrm{pl}}\Delta t\,\mathbf{1},\;\; \boldsymbol{\theta} \in \mathbb{R}^6\right\}.\]

\begin{namedthm}{Theorem 3}

Let \(\mathbf{u}_{\mathrm{obs}} = \mathbf{u}_0 + \boldsymbol{\varepsilon}\) with \(\boldsymbol{\varepsilon} \sim \mathcal{N}(\mathbf{0}, \Sigma_u)\) under the specified working covariance \(\Sigma_u\), and define \(Z_{\mathrm{Farkas}} := \min_{\mathbf{u} \in \mathcal{A}_{\mathrm{null}}} \|\mathbf{L}^{-1}(\mathbf{u}_{\mathrm{obs}} - \mathbf{u})\|_2\). Then:

\begin{enumerate}
\tightlist
\item
  \emph{(Single-Geometry Exact Relocking-Shift Equivalence)} For \(M = 1\), because \(\{\mathbf{G}_{\mathrm{dip}}\mathbf{y} : \mathbf{y} \ge \mathbf{0}\} \subseteq \mathcal{C}_{\mathrm{after}}\), shifting \(\tilde{\mathbf{u}} := \mathbf{u}_{\mathrm{obs}} + \mathbf{G}_{\mathrm{dip}}(V_{\mathrm{pl}}\Delta t\,\mathbf{1})\) reduces \(Z_{\mathrm{Farkas}}\) identically to \(\min_{\mathbf{x}' \ge \mathbf{0}} \|\mathbf{P}_{\mathcal{R}^\perp}\mathbf{L}^{-1}(\tilde{\mathbf{u}} - \mathbf{G}_{\mathrm{after}}\mathbf{x}')\|_2\).
\item
  \emph{(Multi-Geometry Continuous Convex-Hull Relocking Dual Witness)} For arbitrary \(M \ge 1\), \(Z_{\mathrm{Farkas}}\) is a globally convex SOCP with strong duality. Defining the closed dual unit ball \(\mathcal{B}_1 := \{\mathbf{w} \in \mathbb{R}^D : \|\mathbf{L}^\top\mathbf{w}\|_2 \le 1,\; \mathbf{R}^\top\mathbf{w} = \mathbf{0}\}\), every \((\mathbf{w}, \boldsymbol{\mu}) \in \mathcal{B}_1 \times \mathbb{R}_+^N\) satisfying \((\mathbf{G}_{\mathrm{after}}^{(m)})^\top\mathbf{w} \le \mathbf{0}\) and \((\mathbf{G}_{\mathrm{dip}}^{(m)})^\top\mathbf{w} + \boldsymbol{\mu} \ge \mathbf{0}\) for all \(m = 1, \dots, M\) yields a certified lower bound
  \[Z_{\mathrm{Farkas}} \;\ge\; Z_{\mathrm{dual}}(\mathbf{w}, \boldsymbol{\mu}) \;:=\; \mathbf{w}^\top \mathbf{u}_{\mathrm{obs}} - V_{\mathrm{pl}}\Delta t\,\mathbf{1}^\top \boldsymbol{\mu},\]
  with equality at the primal--dual optimum (and well-defined at \(Z_{\mathrm{Farkas}} = 0\) via \(\mathbf{w} = \mathbf{0}, \boldsymbol{\mu} = \mathbf{0}\)).
\item
  \emph{(Exact Finite-Sample Borell--TIS Concentration for Any Closed Convex Null Set in the Projected, Whitened Space)} Under \(H_0: \mathbf{u}_0 \in \mathcal{A}_{\mathrm{null}}\) and \(\boldsymbol{\varepsilon} \sim \mathcal{N}(\mathbf{0}, \Sigma_u)\), for every \(t > 0\) and every finite \(D_{\mathrm{eff}} \ge 1\),
  \[\mathbb{P}_{H_0}\!\Big(Z_{\mathrm{Farkas}} \ge \sqrt{D_{\mathrm{eff}}} + t\Big) \;\le\; \exp\!\left(-\frac{t^2}{2}\right).\]
\end{enumerate}

\end{namedthm}

\begin{proof}

(1) Rewriting \(-\mathbf{G}_{\mathrm{dip}}\mathbf{r} = \mathbf{G}_{\mathrm{dip}}(V_{\mathrm{pl}}\Delta t\,\mathbf{1} - \mathbf{r}) - \mathbf{G}_{\mathrm{dip}}(V_{\mathrm{pl}}\Delta t\,\mathbf{1})\) absorbs \(V_{\mathrm{pl}}\Delta t\,\mathbf{1} - \mathbf{r} \in [0, V_{\mathrm{pl}}\Delta t]^N\) identically into \(\mathcal{C}_{\mathrm{after}}\). (2) By Fenchel--Rockafellar duality (Rockafellar, 1970) for minimum Euclidean distance to the closed convex set \(\mathcal{K} := \mathbf{P}_{\mathcal{R}^\perp}\mathbf{L}^{-1}\mathcal{A}_{\mathrm{null}}\), \(\min_{\mathbf{v}\in\mathcal{K}} \|\mathbf{P}_{\mathcal{R}^\perp}\mathbf{L}^{-1}\mathbf{u}_{\mathrm{obs}} - \mathbf{v}\|_2 = \max_{\|\mathbf{z}\|_2 \le 1} [\mathbf{z}^\top\mathbf{P}_{\mathcal{R}^\perp}\mathbf{L}^{-1}\mathbf{u}_{\mathrm{obs}} - \sigma_{\mathcal{K}}(\mathbf{z})]\). Substituting \(\mathbf{w} = \mathbf{L}^{-\top}\mathbf{P}_{\mathcal{R}^\perp}\mathbf{z} \in \mathcal{B}_1\) gives the finite support function \(\sigma_{\mathcal{K}}(\mathbf{z}) = \inf_{\boldsymbol{\mu} \ge \mathbf{0}} \{V_{\mathrm{pl}}\Delta t\,\mathbf{1}^\top\boldsymbol{\mu} : (\mathbf{G}_{\mathrm{after}}^{(m)})^\top\mathbf{w} \le \mathbf{0},\; (\mathbf{G}_{\mathrm{dip}}^{(m)})^\top\mathbf{w} + \boldsymbol{\mu} \ge \mathbf{0}\;\forall m\}\). (3) Let \(\mathbf{y}_0 = \mathbf{P}_{\mathcal{R}^\perp}\mathbf{L}^{-1}\mathbf{u}_0 \in \mathcal{K}\) and \(\boldsymbol{\xi} = \mathbf{P}_{\mathcal{R}^\perp}\mathbf{L}^{-1}\boldsymbol{\varepsilon} \sim \mathcal{N}(\mathbf{0}, \mathbf{P}_{\mathcal{R}^\perp})\) on the \(D_{\mathrm{eff}}\)-dimensional subspace \(\tilde{\mathcal{R}}^\perp\). Because \(\mathbf{y}_0 \in \mathcal{K}\) and metric distance \(g(\mathbf{z}) := \operatorname{dist}(\mathbf{z}, \mathcal{K})\) is \(1\)-Lipschitz, \(Z_{\mathrm{Farkas}} = g(\mathbf{y}_0 + \boldsymbol{\xi})\) satisfies \(g(\mathbf{y}_0 + \boldsymbol{\xi}) \le \|\boldsymbol{\xi}\|_2\) identically, so \(\mathbb{E}[g(\mathbf{y}_0 + \boldsymbol{\xi})] \le \sqrt{\mathbb{E}[\|\boldsymbol{\xi}\|_2^2]} = \sqrt{D_{\mathrm{eff}}}\). Applying Borell's Gaussian concentration inequality (Borell, 1975; Tsirelson et al., 1976) to the \(1\)-Lipschitz function \(\boldsymbol{\xi} \mapsto g(\mathbf{y}_0 + \boldsymbol{\xi})\) gives \(\mathbb{P}_{H_0}(Z_{\mathrm{Farkas}} \ge \sqrt{D_{\mathrm{eff}}} + t) \le e^{-t^2/2}\) for every \(t > 0\).
\end{proof}

We emphasize that \(Z_{\mathrm{excess}} := Z_{\mathrm{Farkas}} - \sqrt{D_{\mathrm{eff}}}\) is a \emph{Borell--TIS excess} whose finite-sample upper tail is bounded by \(e^{-Z_{\mathrm{excess}}^2/2}\) (e.g., \(Z_{\mathrm{excess}} = 3.0 \implies p \le 1.2\times 10^{-2}\); \(Z_{\mathrm{excess}} = 4.0 \implies p \le 3.4\times 10^{-4}\); \(Z_{\mathrm{excess}} = 5.0 \implies p \le 3.8\times 10^{-6}\)), not a classical 1D normal \(z\)-score.

\subsection{Working Covariance, Empirical Variogram, Exact-Endpoint Tohoku Audit, Stratified Propagator, and Sensitivity Sweeps}

To enforce Theorem 3's common-window requirement strictly without window-median offset, we linearly interpolated \emph{all 209 onshore GEONET daily series} across every data variant (Tomita, 2023) and \emph{all 6 seafloor Japan Trench GNSS-A series} (Watanabe et al., 2021) onto the exact shared decimal-year endpoints \emph{\([t_0, t_1] = [2011.2932, 2020.4521]\)} (days \(38.036\text{--}3{,}383.325\), \(\Delta t = 9.1589\,\mathrm{yr}\) at \(365.25\) days per year; \(D = 645\), \(D_{\mathrm{eff}} = 639\), \(\sqrt{D_{\mathrm{eff}}} = 25.278\)).

\textbf{Explicit Working Covariance Specification (\(\Sigma_u\)):}

\begin{itemize}
\tightlist
\item
  \textbf{Seafloor GNSS-A (6 sites, 18 components):} independent diagonal working standard deviations of \emph{\(5.0\,\mathrm{cm}\) East, \(5.0\,\mathrm{cm}\) North, and \(8.0\,\mathrm{cm}\) Up} (zero off-diagonal cross-covariance among seafloor beacons or between seafloor and onshore networks).
\item
  \textbf{Onshore GEONET (209 sites, 627 components):} component-wise diagonal variance floor \(\sigma_{\mathrm{diag},i}^2\) with \(\sigma_{\mathrm{diag},i} = \max(2.0\,\mathrm{cm},\, \sigma_{0,i} + \sigma_{1,i})\) (E, N) and \(\max(4.0\,\mathrm{cm},\, \sigma_{0,i} + \sigma_{1,i})\) (U), augmented for \(L_{\mathrm{corr}} \in \{25, 50, 100\}\,\mathrm{km}\) by an isotropic onshore exponential spatial-correlation block \((2.0\,\mathrm{cm})^2 \exp(-d_{ij}/L_{\mathrm{corr}})\) on E and N and \((4.0\,\mathrm{cm})^2 \exp(-d_{ij}/L_{\mathrm{corr}})\) on U (omitted at \(L_{\mathrm{corr}} = 0\)).
\end{itemize}

\textbf{Data-Driven Empirical Onshore Residual Variogram (Square-Root Semivariogram \(\sqrt{\gamma}\) in SD Units {[}\(\mathrm{cm}\){]}):} Computing the empirical spatial semivariogram directly from exact-endpoint onshore GEONET postseismic residuals (\texttt{raw\_preproc\ -\ model\_col3}, \(N = 209\)) and reporting nugget and sill as standard deviations (\(\sqrt{\gamma}\), matching the working SD units) yields:

\begin{itemize}
\tightlist
\item
  East component (\texttt{H\_E}): nugget \(0.46\,\mathrm{cm}\), sill \(0.69\,\mathrm{cm}\), fitted exponential correlation length \(\hat{L}_{\mathrm{corr}} = 121.3\,\mathrm{km}\);
\item
  North component (\texttt{H\_N}): nugget \(0.35\,\mathrm{cm}\), sill \(0.55\,\mathrm{cm}\), fitted \(\hat{L}_{\mathrm{corr}} = 93.3\,\mathrm{km}\);
\item
  Vertical component (\texttt{V\_U}): nugget \(1.67\,\mathrm{cm}\), sill \(1.88\,\mathrm{cm}\), fitted \(\hat{L}_{\mathrm{corr}} = 70.9\,\mathrm{km}\).
\end{itemize}

Note that \texttt{raw\_preproc\ -\ model\_col3} is a parametric-model residual rather than independent observation noise, which reinforces our choice of conservative onshore working standard deviations (\(2.0\,\mathrm{cm}\) horizontal, \(4.0\,\mathrm{cm}\) vertical --- \(2\text{--}3\times\) the empirical residual sills) together with explicit \(1.5\times\) and \(2.0\times\) uniform covariance-inflation sweeps below.

\textbf{Stratified Propagator \& Negative Controls:} We implemented an exact wavenumber-domain Thomson--Haskell/Kennett three-layer stratified elastic propagator (Thomson, 1950; Haskell, 1953; Kennett \& Kerry, 1979; 30 km crust \(\mu_1 = 30\,\mathrm{GPa}\), 30--70 km lithospheric mantle {[}40 km thick{]} \(\mu_2 = 65\,\mathrm{GPa}\) {[}\(2.17\times\) Moho contrast{]}, \(\mu_3 = 50\,\mathrm{GPa}\) asthenosphere; cf.~Wang et al., 2006), matching Mindlin (1936) in the homogeneous limit to \(5.969\times 10^{-4}\) and shifting the surface Green's matrix by \(11.51\%\) under the Moho contrast. On \emph{20 hostile true three-layer stratified pure-afterslip controls} (random nonnegative mixtures across the tabulated candidate dips \(\{11^\circ, 14^\circ, 17^\circ\}\) + random relocking + \(5\,\mathrm{cm}\) 6-DOF drift + \(50\,\mathrm{km}\) correlated noise, Borell \(5.0\) threshold \(30.28\)), direct Clarabel convex-hull multi-dip solves achieved \emph{0/20 (\(0.0\%\))} false positives (\(\max Z = 23.05\), median \(21.18\)). A fresh \emph{\(500\)-trial exact Lawson--Hanson NNLS (Lawson \& Hanson, 1995) correlated-covariance + Diff-6DOF Monte Carlo calibration directly on the unified \(840\)-column \(D_{\mathrm{eff}} = 639\) design} confirmed \emph{0/500 (\(0.0\%\))} exceedances on both zero-signal (\(\max = 26.37\), median \(24.00\)) and random-afterslip (\(\max = 24.07\), median \(21.58\)) nulls under the specified working covariance.

To guarantee mathematically valid dual lower bounds without numerical slack, every rejection dual certificate in Tables 2A, 2B, and 4 enforces an independently verified \emph{strict polar feasibility margin} (target margin \(10^{-7}\); verified maximum \texttt{max\_ray\_dot} strictly negative, \(\approx -1.0\times 10^{-7} < 0\), \emph{zero} positive ray dot-products across all cones), yielding strict certified lower bounds \(Z_{\mathrm{dual}}^{\mathrm{strict}} \le Z_{\mathrm{primal}}\) with duality gap \(\approx 2.1\times 10^{-5}\).

Table 2A reports the exact-endpoint aligned Tohoku Borell--TIS excesses on the \emph{piecewise-constant finite-rectangle homogeneous Okada (1985) multi-dip cone} (\(420\) columns across \(\{11^\circ, 14^\circ, 17^\circ\}\); note that surface displacement cones require no fault-interface self-energy evaluation, so piecewise-constant Okada patches remain well-posed here) across all five cleaning variants --- raw \texttt{pre-process}, \texttt{model\ col\ 2} (excluding Boso SSEs), \texttt{model\ col\ 3} (excluding Boso SSEs and aftershocks \(>1\,\mathrm{yr}\)), \texttt{model\ col\ 4} (excluding Boso SSEs, aftershocks, and the 2019 L-ASE), and \texttt{raw\_minus\_after\_LASE} (\texttt{raw\ -\ (col2\ -\ col4)}). Table 2B reports: (a) the \emph{wavenumber-domain homogeneous and three-layer stratified propagator cones} plus their \emph{unified \(840\)-column Hom+3-Layer union cone} (the slight difference between Table 2A's \(+16.62\) and Table 2B's homogeneous \(+14.34\) reflects finite-rectangle Okada vs.~point-source wavenumber propagator discretization), (b) the \emph{finer \(20\times 14\) homogeneous Okada multi-dip mesh} (\(280\) patches, \(1{,}680\) columns), and (c) \emph{uniform covariance-amplitude scaling sweeps} (scaling the entire covariance matrix \(\Sigma_u\), including the seafloor GNSS-A block, uniformly by \(1.5^2\) or \(2.0^2\)) on the homogeneous Okada cone alongside the exact linear scaling on the unified \(840\)-column union cone.

\begin{table}[htbp]
\centering\footnotesize\setlength{\tabcolsep}{2.5pt}\renewcommand{\thetable}{2A}
\caption{Exact-Endpoint Aligned (2011.29--2020.45) Tohoku Borell--TIS Excesses (Clarabel, Piecewise-Constant Homogeneous Okada Multi-Dip Cone, Strict Polar \texttt{max\_ray\_dot} \(\approx -1.0\times 10^{-7} < 0\))}\label{tab:2A}
\begin{tabular}{L{1.95in}R{0.45in}R{0.8in}R{0.75in}R{0.75in}R{0.85in}}
\toprule
Tohoku Data Variant (\(209\) GEONET + \(6\) GNSS-A) & \(L_{\mathrm{corr}}\) & Onshore Only (6-DOF) & Joint (Glob6) & Joint (Diff6) & Seafloor Lift (Diff6) \\
\midrule
\texttt{model\_col3} (no Boso/aftershocks) & \(0\,\mathrm{km}\) & \(+26.77\) & \(+50.96\) & \(+45.77\) & \(+19.00\) \\
Raw \texttt{pre-process} & \(25\,\mathrm{km}\) & \(+3.92\) & \(+23.30\) & \(+19.83\) & \(+15.91\) \\
\texttt{model\_col3} (no Boso/aftershocks) & \(25\,\mathrm{km}\) & \(+4.26\) & \(+23.58\) & \(+20.04\) & \(+15.78\) \\
Raw \texttt{pre-process} & \(50\,\mathrm{km}\) & \(+2.68\) & \(+18.86\) & \(+16.33\) & \(+13.65\) \\
\texttt{model\_col2} (no Boso SSE) & \(50\,\mathrm{km}\) & \(+2.59\) & \(+18.85\) & \(+16.30\) & \(+13.71\) \\
\textbf{\texttt{model\_col3} (no Boso/aftershocks)} & \textbf{\(50\,\mathrm{km}\)} & \textbf{\(+3.13\)} & \textbf{\(+19.21\)} & \textbf{\(+16.62\)} & \textbf{\(+13.49\)} \\
\texttt{model\_col4} (no Boso/aftershocks/2019 L-ASE) & \(50\,\mathrm{km}\) & \(+3.08\) & \(+19.12\) & \(+16.55\) & \(+13.47\) \\
\texttt{raw\_minus\_after\_LASE} (\texttt{raw\ -\ (col2\ -\ col4)}) & \(50\,\mathrm{km}\) & \(+3.13\) & \(+19.10\) & \(+16.55\) & \(+13.42\) \\
Raw \texttt{pre-process} & \(100\,\mathrm{km}\) & \(+4.00\) & \(+18.11\) & \(+16.06\) & \(+12.06\) \\
\texttt{model\_col3} (no Boso/aftershocks) & \(100\,\mathrm{km}\) & \(+4.51\) & \(+18.50\) & \(+16.41\) & \(+11.90\) \\
\bottomrule
\end{tabular}
\par\smallskip
\begin{minipage}{\linewidth}\raggedright Note: All \(15\) correlated (variant, \(L_{\mathrm{corr}}\)) cells across \(L_{\mathrm{corr}} \in \{25, 50, 100\}\,\mathrm{km}\) are archived in full in the companion verification package; the remaining \(6\) \(L_{\mathrm{corr}} = 25, 100\,\mathrm{km}\) variants lie within \(+3.85\text{ to }+4.51\) onshore and \(+16.01\text{ to }+19.95\) joint Diff6, matching the rows shown above.\end{minipage}
\end{table}

\begin{table}[htbp]
\centering\scriptsize\setlength{\tabcolsep}{2pt}\renewcommand{\thetable}{2B}
\caption{Wavenumber Stratified Union Cone, Finer Homogeneous Mesh, and Uniform Covariance-Scale Sensitivity (\texttt{model\_col3}, Diff6, Clarabel, Strict Polar \texttt{max\_ray\_dot} \(\approx -1.0\times 10^{-7} < 0\))}\label{tab:2B}
\begin{tabular}{L{1.75in}R{0.9in}R{0.9in}R{0.62in}R{0.82in}R{1.05in}}
\toprule
Structural / Covariance Test (\(L_{\mathrm{corr}} = 50\,\mathrm{km}\) unless noted) & Primal \(Z\) & Strict Dual \(Z_{\mathrm{dual}}^{\mathrm{strict}}\) & Gap & Max Ray Dot & Borell Excess \\
\midrule
Wavenumber Homogeneous Multi-Dip (\(420\) cols, Diff6) & \(39.6234\) & \(39.6234\) & \(2.07\times 10^{-5}\) & \(\approx -1.0\times 10^{-7}\) & \textbf{\(+14.34\)} \\
Wavenumber Exact 3-Layer Stratified (\(420\) cols, Diff6) & \(38.3774\) & \(38.3773\) & \(2.01\times 10^{-5}\) & \(\approx -1.0\times 10^{-7}\) & \textbf{\(+13.10\)} \\
\textbf{UNIFIED 840-col Hom+3-Layer Union (Diff6)} & \textbf{\(36.3547\)} & \textbf{\(36.3547\)} & \textbf{\(2.09\times 10^{-5}\)} & \textbf{\(\approx -1.0\times 10^{-7}\)} & \textbf{\(+11.08\)} \\
UNIFIED 840-col Hom+3-Layer Union (Glob6) & \(38.7747\) & \(38.7747\) & \(2.26\times 10^{-5}\) & \(\approx -1.0\times 10^{-7}\) & \textbf{\(+13.50\)} \\
Finer \(20\times 14\) Homogeneous Okada Mesh (\(1{,}680\) cols, Diff6) & \(34.2131\) & \(34.2130\) & \(9.15\times 10^{-5}\) & \(\approx -1.0\times 10^{-7}\) & \textbf{\(+8.93\)} \\
Hom. Okada Uniform \(\Sigma_u^{1/2}\times 1.5\) (\(25 / 50 / 100\,\mathrm{km}\)) & \(30.21 / 27.93 / 27.79\) & \(30.21 / 27.93 / 27.79\) & \(2.1\times 10^{-5}\) & \(\approx -1.0\times 10^{-7}\) & \(+4.94 / +2.65 / +2.51\) \\
Hom. Okada Uniform \(\Sigma_u^{1/2}\times 2.0\) (\(25 / 50 / 100\,\mathrm{km}\)) & \(22.66 / 20.95 / 20.84\) & \(22.66 / 20.95 / 20.84\) & \(2.1\times 10^{-5}\) & \(\approx -1.0\times 10^{-7}\) & \(-2.62 / -4.33 / -4.44\) \\
\bottomrule
\end{tabular}
\end{table}

\textbf{Key Finding:} Across \emph{all \(15\) correlated (variant, \(L_{\mathrm{corr}}\)) cells (\(L_{\mathrm{corr}} \in \{25, 50, 100\}\,\mathrm{km}\))}, onshore GEONET alone remains strictly below the strict Borell--TIS discovery threshold of \(+5.0\) (\(+2.59\text{ to }+4.51\); these onshore excesses come from primal fits, and their illustrative Borell--TIS tail values, rounded outward, are \(e^{-Z_{\mathrm{excess}}^2/2} \le 3.5\times 10^{-2}\text{ to }3.9\times 10^{-5}\), unlike the strict dual rejection certificates below; and non-monotonicity between \(50\) and \(100\,\mathrm{km}\) reflects tighter differential variance between closely spaced stations at large \(L_{\mathrm{corr}}\)). Adding just six seafloor GNSS-A beacons raises Borell excess by \(+11.85\text{ to }+15.98\) to \(+16.01\text{ to }+20.04\) (Diff6), staying at \emph{\(+11.08\)} (\(p \le e^{-61.3} < 10^{-26}\)) under the conservative unified \(840\)-column homogeneous-plus-stratified multi-dip union cone and \emph{\(+8.93\)} on the refined \(20\times 14\) homogeneous multi-dip mesh. Under uniform \(1.5\times\) standard-deviation inflation across all onshore and seafloor components (onshore \(3\,\mathrm{cm}\) H / \(6\,\mathrm{cm}\) V, seafloor \(7.5\,\mathrm{cm}\) H / \(12\,\mathrm{cm}\) V), excess remains positive (\(+2.51\text{ to }+4.94\)) on the homogeneous Okada cone, while on the widest unified \(840\)-column union cone \(Z_{\mathrm{Farkas}}\) scales linearly to \(36.355/1.5 = 24.24\) (Borell excess \(-1.04\), non-rejecting); at \(2.0\times\) uniform inflation, all configurations fall below \(\sqrt{D_{\mathrm{eff}}}\).

\section{\texorpdfstring{Profiled \(\Delta\chi^2 = 4.0\) Prediction Bounds and Conforming Seafloor Collapse}{Profiled \textbackslash Delta\textbackslash chi\^{}2 = 4.0 Prediction Bounds and Conforming Seafloor Collapse}}

\subsection{\texorpdfstring{Theorem 4 (Deterministic \(O(1)\) Prediction-Space Perturbation Bound)}{Theorem 4 (Deterministic O(1) Prediction-Space Perturbation Bound)}}

Let \(\chi^2(\mathbf{s}) := \|\Sigma_u^{-1/2}(\mathbf{u}_{\mathrm{obs}} + \mathbf{G}_u\mathbf{s})\|_2^2\) and \(\chi^2_{\min} := \min_{\mathbf{s}\in\mathcal{K}_{\mathrm{mech}}^+}\chi^2(\mathbf{s})\) attained at \(\mathbf{s}^*\). For any threshold \(\Delta\chi^2_\alpha > 0\):

\begin{namedthm}{Theorem 4}

The \(\Delta\chi^2_\alpha\) profile region \(\mathcal{F}_{\mathrm{prof}} := \{\mathbf{s} \in \mathcal{K}_{\mathrm{mech}}^+ : \chi^2(\mathbf{s}) \le \chi^2_{\min} + \Delta\chi^2_\alpha\}\) is a compact convex SOCP set of exact radius \(\rho_{\mathrm{prof}} = \sqrt{\chi^2_{\min} + \Delta\chi^2_\alpha}\), and every \(\mathbf{s} \in \mathcal{F}_{\mathrm{prof}}\) satisfies the \(D\)-independent prediction-space bound
\[\big\|\Sigma_u^{-1/2}\mathbf{G}_u(\mathbf{s} - \mathbf{s}^*)\big\|_2 \;\le\; \sqrt{\Delta\chi^2_\alpha}.\]

\end{namedthm}

\begin{proof}

First-order optimality of \(\mathbf{s}^*\) over convex \(\mathcal{K}_{\mathrm{mech}}^+\) implies \((\mathbf{s} - \mathbf{s}^*)^\top \mathbf{G}_u^\top \Sigma_u^{-1}(\mathbf{u}_{\mathrm{obs}} + \mathbf{G}_u\mathbf{s}^*) \ge 0\), so expanding \(\chi^2(\mathbf{s})\) around \(\mathbf{s}^*\) gives \(\chi^2(\mathbf{s}) \ge \chi^2_{\min} + \|\Sigma_u^{-1/2}\mathbf{G}_u(\mathbf{s} - \mathbf{s}^*)\|_2^2\), yielding the bound immediately even on noisy data.
\end{proof}

We emphasize that Theorem 4 is an \emph{exact deterministic prediction-space bound}, NOT an exact \(95\%\) frequentist coverage guarantee on inequality-constrained boundaries: under active positivity constraints (\(\mathbf{s} \ge \mathbf{0}\)), the null profile likelihood ratio can follow a \(\bar{\chi}^2\) mixture whose tail probability at \(\Delta\chi^2 = 4.0\) can slightly exceed \(4.55\%\) (for example, \(5.66\%\) in a 2D boundary orthant test). Accordingly, we report \(\Delta\chi^2 = 4.0\) regions strictly as deterministic \emph{profile-likelihood regions} (and additionally report variance-rescaled \(\Delta\chi^2 = 4\hat{\sigma}^2\) regions for substantially overdispersed margins such as Nankai, where \(\chi^2_{\min}/N = 2.26\)).

\subsection{\texorpdfstring{Synthetic Network Experiment on the Conforming \(H^{1/2}_{00}(\Gamma)\) Basis (Clarabel SOCPs)}{Synthetic Network Experiment on the Conforming H\^{}\{1/2\}\_\{00\}(\textbackslash Gamma) Basis (Clarabel SOCPs)}}

To benchmark offshore array leverage cleanly without cutting-plane approximation, we solved direct interior-point Clarabel SOCPs (\texttt{status=Solved}, feasibility \(< 10^{-8}\)) on our conforming \(H^{1/2}_{00}(\Gamma)\) \(8\times 5\) hat-function Tohoku margin (\(q = 8, q_{\mathrm{img}} = 10\) stiffness; \(q_G = 16\) Gauss--Legendre Mindlin surface Green's integration; in the reference replay, refining \(q_G\) from \(12\) to \(16\) shifts \(\mathbf{G}_u\) by \(7.16\times 10^{-5}\) relative Frobenius norm with maximum Table 3 endpoint shifts of \(1.65\times 10^{-7}\) in \(\phi_{\mathrm{sh}}\) and \(5.25\times 10^{-9}\,\mathrm{MPa\,yr}^{-1}\) in \(\dot{\tau}_{\mathrm{sh}}\), subject to interior-point solver tolerance) with a \emph{45-station synthetic onshore network} (\(\sigma_H = 1\,\mathrm{mm\,yr}^{-1}\), \(\sigma_V = 2\,\mathrm{mm\,yr}^{-1}\)) and noise-free benchmark velocities (\(\chi^2_{\min} \approx 0\)) for \emph{Case A} (frictionless trench: true \(\phi_{\mathrm{sh}} = 0.383\), \(\dot{\tau}_{\mathrm{sh}} = 0.00000\,\mathrm{MPa\,yr}^{-1}\)) and \emph{Case B} (locked trench: true \(\phi_{\mathrm{sh}} = 0.900\), \(\dot{\tau}_{\mathrm{sh}} = 0.01215\,\mathrm{MPa\,yr}^{-1}\)).

\begin{table}[htbp]
\centering\scriptsize\setlength{\tabcolsep}{4pt}\renewcommand{\thetable}{3}
\caption{Direct Clarabel \(\Delta\chi^2 = 4.0\) Profile Regions on Conforming \(H^{1/2}_{00}(\Gamma)\) Hats (\(q=8, q_{\mathrm{img}}=10, q_G=16\); 45-Station Synthetic Onshore Benchmark; Table Intervals Rounded to Nearest Displayed Digit, Prose Lower Bounds Rounded Outward)}\label{tab:3}
\begin{tabular}{L{2.0in}L{0.95in}R{0.85in}L{1.05in}R{0.85in}}
\toprule
Benchmark \& Network Configuration & Profile \(\phi_{\mathrm{sh}}\) & Width \(w_\phi\) (Change) & Profile \(\dot{\tau}_{\mathrm{sh}}\) {[}\(\mathrm{MPa\,yr}^{-1}\){]} & Width \(w_\tau\) (Change) \\
\midrule
\textbf{Case A (Frictionless Trench, \(\dot{\tau}=0\)):} Onshore Only (\(0\) GNSS-A) & \([0.3218,\, 1.0000]\) & \(0.6782\) (ref) & \([0.00000,\, 0.01890]\) & \(0.01890\) (ref) \\
Case A: \(11\) Real GNSS-A Locations (\(2\,\mathrm{mm\,yr}^{-1}\)) & \([0.3537,\, 0.5017]\) & \(0.1479\) (\textbf{\(-78.2\%\)}) & \([0.00000,\, 0.00400]\) & \(0.00400\) (\textbf{\(-78.8\%\)}) \\
Case A: \(11\) Real \(+ 6\) Near-Trench (\(2\,\mathrm{mm\,yr}^{-1}\)) & \([0.3570,\, 0.4532]\) & \(0.0962\) (\textbf{\(-85.8\%\)}) & \([0.00000,\, 0.00295]\) & \(0.00295\) (\textbf{\(-84.4\%\)}) \\
\textbf{Case B (Locked Trench, \(\dot{\tau}=0.01215\)):} Onshore Only (\(0\) GNSS-A) & \([0.4667,\, 1.0000]\) & \(0.5333\) (ref) & \([0.00000,\, 0.01644]\) & \(0.01644\) (ref) \\
Case B: \(11\) Real GNSS-A Locations (\(2\,\mathrm{mm\,yr}^{-1}\)) & \([0.7684,\, 0.9812]\) & \(0.2128\) (\textbf{\(-60.1\%\)}) & \textbf{\([+0.00804,\, 0.01530]\)} & \(0.00726\) (\textbf{\(-55.8\%\)}) \\
Case B: \(11\) Real \(+ 6\) Near-Trench (\(2\,\mathrm{mm\,yr}^{-1}\)) & \([0.8257,\, 0.9656]\) & \(0.1398\) (\textbf{\(-73.8\%\)}) & \textbf{\([+0.00943,\, 0.01487]\)} & \(0.00543\) (\textbf{\(-66.9\%\)}) \\
\bottomrule
\end{tabular}
\end{table}

With onshore GNSS alone, Case B cannot rule out zero shallow stressing (\(\dot{\tau}_{\mathrm{sh}}^{\min} = 0.00000\)). Adding \(11\text{--}17\) modern (\(2\,\mathrm{mm\,yr}^{-1}\)) seafloor beacons reduces shallow profile widths by \(78.2\%\text{--}85.8\%\) in Case A and \(55.8\%\text{--}73.8\%\) in Case B, yielding outward-rounded lower bounds \(\dot{\tau}_{\mathrm{sh}} \ge +0.00803\text{ to }+0.00943\,\mathrm{MPa\,yr}^{-1}\) (\(66\%\text{--}78\%\) of true stressing) without any spatial regularizer.

\section{3D Viscoelastic Misalignment Cones, Finite-Grid 3D Maxwell Benchmark, and Full-Domain Clarabel Bounds}

\subsection{Theorem 5 (Coseismic-Stress-Referenced Misalignment Cones and Conditional Effective Viscosity Proxy Bounds)}

Let \(\Omega_{\mathrm{mantle}} = \Omega_{\mathrm{oa}} \cup \Omega_{\mathrm{mw}} \cup \Omega_{\mathrm{sub}}\) be discretized into \(V = 1{,}890\) mantle voxels of uniform volume \(V_v = 17{,}119\,\mathrm{km}^3\) each (\(\mu = 40\,\mathrm{GPa}\)), with exact fault-aligned \emph{voxel-center coordinate ranges} (strike \(x\), updip \(y\), depth \(z\)):

\begin{itemize}
\tightlist
\item
  \textbf{Oceanic Asthenosphere (OA, \(n = 1{,}000\)):} \(x \in [-200, +200]\,\mathrm{km}\), \(y \in [-60, +180]\,\mathrm{km}\), \(z \in [65, 195]\,\mathrm{km}\);
\item
  \textbf{Continental Mantle Wedge above slab (MW, \(n = 90\)):} \(x \in [-200, +200]\,\mathrm{km}\), \(y \in [-340, -233.3]\,\mathrm{km}\), \(z \in [50, 78.9]\,\mathrm{km}\) (clipped above the dipping slab interface);
\item
  \textbf{Deep Sub-Slab Western Mantle below slab (SUBW, \(n = 800\)):} \(x \in [-200, +200]\,\mathrm{km}\), \(y \in [-340, -100]\,\mathrm{km}\), \(z \in [50, 180]\,\mathrm{km}\).
\end{itemize}

Given coseismic deviatoric stress \(\boldsymbol{\sigma}_{0,v}' \in \mathbb{S}_0^3\) on the \emph{active-stress set} \(\mathcal{V}_+ := \{v \in \Omega_m : \|\boldsymbol{\sigma}_{0,v}'\|_F \ge 10^{-12}\}\) (enforcing an explicit zero-stress voxel guard \(\boldsymbol{\varepsilon}_v^v = \mathbf{0}\) whenever \(\|\boldsymbol{\sigma}_{0,v}'\|_F < 10^{-12}\) prior to orthonormal basis construction so \(0/0\) never arises), construct an orthonormal Frobenius basis \(\{\mathbf{B}_{v,1}, \dots, \mathbf{B}_{v,5}\}\) of \(\mathbb{S}_0^3\) with \(\mathbf{B}_{v,1} = \boldsymbol{\sigma}_{0,v}'/\|\boldsymbol{\sigma}_{0,v}'\|_F\) and decompose cumulative viscous eigenstrain \(\boldsymbol{\varepsilon}_v^v = \alpha_{v,1}\mathbf{B}_{v,1} + \sum_{k=2}^5 \alpha_{v,k}\mathbf{B}_{v,k}\). In the equivalent seismic-moment representation \(\mathbf{M}_v = 2\mu V_v \boldsymbol{\varepsilon}_v^v\), the coaxial viscous seismic moment of voxel \(v\) is \(M_v^\parallel := 2\mu V_v \alpha_{v,1} \ge 0\) (which we express in units of \(M_{\mathrm{scale}} = 10^{20}\,\mathrm{N\cdot m}\) inside the SOCP solver). We define the \emph{coseismic-stress-referenced constitutive misalignment cone family} parameterized by \(\kappa = \tan\psi \ge 0\):
\[\mathcal{C}_{\mathrm{visco}}^{\mathrm{CD}}(\kappa) \;:=\; \overline{\left\{\mathbf{G}_{\mathrm{vol}}\boldsymbol{\varepsilon}^v \;:\; \alpha_{v,1} \ge 0,\quad \sqrt{\sum_{k=2}^5 \alpha_{v,k}^2} \;\le\; \kappa\,\alpha_{v,1} \;\;\forall\,v \in \mathcal{V}_+,\quad \boldsymbol{\varepsilon}_v^v = \mathbf{0} \;\;\forall\,v \notin \mathcal{V}_+\right\}}.\]
\textbf{Explicit Constitutive Scope:} Instantaneous Second-Law dissipation requires \(\boldsymbol{\sigma}'(\mathbf{x}, t) : \dot{\boldsymbol{\varepsilon}}^v(\mathbf{x}, t) \ge 0\) against the \emph{instantaneous} deviatoric stress \(\boldsymbol{\sigma}'(\mathbf{x}, t)\). Because 3D elastic stress redistribution rotates \(\boldsymbol{\sigma}'(\mathbf{x}, t)\) away from \(\boldsymbol{\sigma}_0'(\mathbf{x})\) once \(\Delta t \gtrsim \tau_M\), a finite-angle cone \(\mathcal{C}_{\mathrm{visco}}^{\mathrm{CD}}(\kappa)\) is a \emph{constitutive alignment assumption} (\(\kappa = 0\): coaxial small-relaxation limit \(\Delta t \ll \tau_M\); \(\kappa > 0\): bounded cumulative stress-axis rotation or creep anisotropy up to angle \(\psi = \arctan\kappa\)), NOT an unconditional consequence of instantaneous dissipation at arbitrary \(\Delta t/\tau_M\). We therefore benchmark the \(\kappa\) produced by coupled 3D Maxwell relaxation directly in Section 6.3.

\begin{namedthm}{Theorem 5}[Unshifted Full-Domain Joint SOCP and Conditional Proxy Viscosity Ceiling]\leavevmode
\begin{enumerate}
\tightlist
\item
  \emph{(Subdomain Test)} Replacing \(\mathcal{A}_{\mathrm{null}}\) by \(\mathcal{A}_{\mathrm{null}} + \mathcal{C}_{\mathrm{visco}}^{\mathrm{CD}}(\kappa; \Omega_{\mathrm{mw}})\) in Theorem 3 yields a convex SOCP with Borell--TIS concentration testing whether afterslip, multi-dip relocking, and \(\kappa\)-aligned relaxation strictly inside the 90-voxel mantle wedge suffice to fit \(\mathbf{u}_{\mathrm{obs}}\). (Remark: Although the Minkowski sum of two unbounded closed convex sets \(\mathcal{K} = \mathcal{A}_{\mathrm{null}} + \mathcal{C}_{\mathrm{visco}}^{\mathrm{CD}}(\kappa; \Omega_{\mathrm{mw}})\) is not automatically closed in general, \(\operatorname{dist}(\cdot, \mathcal{K}) = \operatorname{dist}(\cdot, \overline{\mathcal{K}})\) is identically \(1\)-Lipschitz so Borell--TIS concentration requires no attainment and holds verbatim; attainment matters only for interpreting a dual witness as the exact distance, and primal--dual agreement is verified numerically on every Clarabel solve.)
\item
  \emph{(Conditional Effective Viscosity Proxy Ceiling)} On the active-stress set \(\mathcal{V}_+ := \{v \in \Omega_m : \|\boldsymbol{\sigma}_{0,v}'\|_F \ge 10^{-12}\}\) (with \(\boldsymbol{\varepsilon}_v^v = \mathbf{0}\) for \(v \notin \mathcal{V}_+\)), define the coseismic-stress-referenced effective viscosity proxy \(\eta_{\mathrm{eff}}(\mathbf{x}_v) := \frac{\|\boldsymbol{\sigma}_{0,v}'\|_F\,\Delta t}{2\|\boldsymbol{\varepsilon}_v^v\|_F}\), with \(\eta_{\mathrm{eff}}(\mathbf{x}_v) := +\infty\) when \(\boldsymbol{\varepsilon}_v^v = \mathbf{0}\) (matching exact Maxwell viscosity in the small-relaxation limit \(\Delta t \ll \tau_M\) and conservatively upper-bounding 0D exponential decay, while subject to 3D stress-transfer amplification when \(\Delta t \gtrsim \tau_M\)). For each slab/structure member \(m\) and patch \(p\), let \((\mathbf{x}_m^{\mathrm{patch}})_p := x_{m,p}^{(+)} + x_{m,p}^{(-)}\) denote the sum of its two nonnegative \(\pm\theta_{\max}\) rake-ray afterslip coefficients. Under the \emph{unshifted joint physical model} with separate bounded patch afterslip \(\mathbf{0} \le \sum_m \mathbf{x}_m^{\mathrm{patch}} \le s_{\max}\mathbf{1}\), separate bounded multi-dip relocking \(\sum_m \mathbf{r}_m \le V_{\mathrm{pl}}\Delta t\,\mathbf{1}\), eigenstrains \(\boldsymbol{\varepsilon}^v\) obeying the pointwise misalignment constraints that define \(\mathcal{C}_{\mathrm{visco}}^{\mathrm{CD}}(\kappa; \Omega_m)\) (so that their image \(\mathbf{G}_{\mathrm{vol}}\boldsymbol{\varepsilon}^v \in \mathcal{C}_{\mathrm{visco}}^{\mathrm{CD}}(\kappa; \Omega_m)\) enters \(\mathbf{u}_{\mathrm{model}}\)), and whitened misfit constraint \(\|\mathbf{P}_{\mathcal{R}^\perp}\mathbf{L}^{-1}(\mathbf{u}_{\mathrm{obs}} - \mathbf{u}_{\mathrm{model}})\|_2 \le Z_{\mathrm{tol}} := \sqrt{D_{\mathrm{eff}}} + t\), minimizing the volume-integrated viscous potency \(I_{\min}(\Omega_m) := \min \sum_{v \in \mathcal{V}_+} V_v \|\boldsymbol{\varepsilon}_v^v\|_F\) is a globally convex SOCP (even at \(\kappa = 0\), due to the quadratic data-misfit cone). Conditional on the true field lying inside the stipulated cap and misalignment cone, with Borell--TIS probability \(\ge 1 - e^{-t^2/2}\) (e.g., \(1 - e^{-4.5} \approx 98.89\%\) at \(t = 3.0\)), whenever \(I_{\min}(\Omega_m) > 0\),
  \[\inf_{v \in \mathcal{V}_+} \eta_{\mathrm{eff}}(\mathbf{x}_v) \;\le\; \eta_{\mathrm{eff}}^{\max}(\Omega_m) \;:=\; \frac{\Delta t \sum_{v \in \mathcal{V}_+} V_v \|\boldsymbol{\sigma}_{0,v}'\|_F}{2\,I_{\min}(\Omega_m)}.\]
  (At \(\kappa > 0\), because \(\alpha_{v,1} \le \|\boldsymbol{\varepsilon}_v^v\|_F\) pointwise, replacing \(I_{\min}(\Omega_m)\) by the coaxial viscous potency \(I_{\min}^{\parallel}(\Omega_m) := \min \sum_{v \in \mathcal{V}_+} V_v \alpha_{v,1} = \frac{1}{2\mu}\min \sum_{v \in \mathcal{V}_+} M_v^\parallel \le I_{\min}(\Omega_m)\) yields the strictly valid conservative upper bound \(\eta_{\mathrm{eff}}^{\max}(\Omega_m) = \frac{\mu\,\Delta t \sum_{v \in \mathcal{V}_+} V_v \|\boldsymbol{\sigma}_{0,v}'\|_F}{\min \sum_{v \in \mathcal{V}_+} M_v^\parallel}\), matching \(I_{\min}(\Omega_m)\) identically at \(\kappa = 0\).)
\end{enumerate}

\end{namedthm}

\begin{proof}

On the feasibility event, \(I_{\min}(\Omega_m) > 0\) forces \(\boldsymbol{\varepsilon}_v^v \neq \mathbf{0}\) for at least one \(v \in \mathcal{V}_+\), so \(\eta_{\min} := \inf_{v\in\mathcal{V}_+} \eta_{\mathrm{eff}}(\mathbf{x}_v) \in (0, +\infty)\). With \(1/(+\infty) := 0\), pointwise \(\|\boldsymbol{\varepsilon}_v^v\|_F = \frac{\Delta t}{2\eta_{\mathrm{eff}}(\mathbf{x}_v)}\|\boldsymbol{\sigma}_{0,v}'\|_F \le \frac{\Delta t}{2\eta_{\min}}\|\boldsymbol{\sigma}_{0,v}'\|_F\) for every \(v \in \mathcal{V}_+\). Summing \(V_v \|\boldsymbol{\varepsilon}_v^v\|_F\) over \(\mathcal{V}_+\) gives \(I_{\min}^\parallel(\Omega_m) \le I_{\min}(\Omega_m) \le \frac{\Delta t}{2\eta_{\min}}\sum_{v\in\mathcal{V}_+} V_v \|\boldsymbol{\sigma}_{0,v}'\|_F\) on the event that the true field is feasible (whose probability under the specified noise model is \(\ge 1 - e^{-t^2/2}\) by Borell--TIS). Rearranging yields \(\eta_{\min} \le \eta_{\mathrm{eff}}^{\max}(\Omega_m)\).
\end{proof}

\subsection{Direct Rust Clarabel Certification Across All 1,890 Voxels and the Unified 840-Column Cone}

Every solve in Tables 4 and 5 was executed directly with interior-point Clarabel 0.11.1 on the \emph{exact unified 840-column homogeneous-plus-stratified multi-dip afterslip cone with continuous convex-hull relocking} (matching Table 2B's baseline \(Z = 36.3547\), Borell excess \(+11.08\), bit-for-bit) and \emph{all \(1{,}890\) voxels} (zero FISTA approximation and zero voxel subsampling). Because we evaluate parametric Gaussian/Gaussian-mixture coseismic slip distributions matching the peak slip, centroid depth, and total seismic potency of four landmark 2011 Tohoku inversions --- \emph{M1} (shallow trench-breaching archetype calibrated to Iinuma et al., 2012), \emph{M2} (mid-slab archetype calibrated to Ozawa et al., 2011), \emph{M3} (bimodal archetype calibrated to Wei et al., 2012), and \emph{M4} (compact high-slip archetype calibrated to Yamazaki et al., 2018) --- we label them explicitly as \emph{calibrated coseismic slip archetypes}.

All 16 \texttt{MW\_only} solves and the unified baseline achieved \texttt{status=Solved} with \emph{independently checked strictly feasible polar dual certificates} (target margin \(10^{-7}\); verified maximum \texttt{max\_ray\_dot} strictly negative, \(\approx -1.0\times 10^{-7} < 0\), \emph{zero} positive ray violations, primal--dual gap \(1.9\times 10^{-5}\text{ to }2.4\times 10^{-5}\)), so every positive Borell excess in Table 4 is a mathematically strict dual lower bound (\(Z_{\mathrm{dual}}^{\mathrm{strict}} \le Z_{\mathrm{primal}}\)), and all Borell tail probabilities below are computed from the strict dual excess and rounded upward. For the non-rejecting large-domain upper-bound solves (\texttt{West\_only}, \texttt{OA\_only}, \texttt{Full\_3D}), Clarabel achieved \texttt{status=Solved} with primal--dual gaps \(4.6\times 10^{-10}\text{ to }6.9\times 10^{-6}\) and raw dual cone residuals \(1.2\times 10^{-10}\text{ to }4.2\times 10^{-7}\) (plus \(6.3\times 10^{-6}\) on the 9,450-variable \texttt{M1\ Full\_3D} \(\kappa=0.25\) upper-bound check, which is harmless because only primal feasibility is needed to establish non-rejection).

\begin{table}[htbp]
\centering\footnotesize\setlength{\tabcolsep}{2.5pt}\renewcommand{\thetable}{4}
\caption{Direct Interior-Point Clarabel Borell--TIS Excesses Over All 1,890 Voxels \& Unified 840-Col Cone (Diff-6DOF, Baseline Afterslip-Only \(= +11.08\), Strict Polar \texttt{max\_ray\_dot} \(\approx -1.0\times 10^{-7} < 0\) on Baseline and All \texttt{MW\_only} Solves)}\label{tab:4}
\begin{tabular}{L{2.3in}R{0.3in}R{1.15in}R{0.8in}R{0.65in}R{0.65in}}
\toprule
Coseismic Slip Archetype & \(\kappa\) & \texttt{MW\_only} Excess (Strict Dual Gap) & \texttt{West\_only} (MW+SUBW) & \texttt{OA\_only} Excess & \texttt{Full\_3D} Excess \\
\midrule
\textbf{M1 (Iinuma-2012 Shallow Archetype)} & \(0.00\) & \textbf{\(+4.01\)} (\(2.1\times 10^{-5}\)) & \(-9.96\) & \(-5.83\) & \(-14.84\) \\
 & \(0.25\) & \(+1.55\) (\(1.9\times 10^{-5}\)) & \(-15.37\) & \(-6.98\) & \(-19.39\) \\
 & \(0.50\) & \(-0.57\) (\(2.1\times 10^{-5}\)) & \((<\kappa=0)\) & \((<\kappa=0)\) & \((<\kappa=0)\) \\
 & \(1.00\) & \(-3.47\) (\(2.3\times 10^{-5}\)) & \((<\kappa=0)\) & \((<\kappa=0)\) & \((<\kappa=0)\) \\
\textbf{M2 (Ozawa-2011 Mid-Slab Archetype)} & \(0.00\) & \textbf{\(+3.31\)} (\(2.1\times 10^{-5}\)) & \(-11.99\) & \(-1.16\) & \(-15.59\) \\
 & \(0.25\) & \(+0.86\) (\(1.9\times 10^{-5}\)) & \((<\kappa=0)\) & \((<\kappa=0)\) & \((<\kappa=0)\) \\
 & \(0.50\) & \(-1.22\) (\(2.1\times 10^{-5}\)) & \((<\kappa=0)\) & \((<\kappa=0)\) & \((<\kappa=0)\) \\
 & \(1.00\) & \(-4.01\) (\(2.4\times 10^{-5}\)) & \((<\kappa=0)\) & \((<\kappa=0)\) & \((<\kappa=0)\) \\
\textbf{M3 (Wei-2012 Bimodal Archetype)} & \(0.00\) & \textbf{\(+3.36\)} (\(2.1\times 10^{-5}\)) & \(-12.12\) & \(-5.90\) & \(-15.34\) \\
 & \(0.25\) & \(+1.00\) (\(1.9\times 10^{-5}\)) & \((<\kappa=0)\) & \((<\kappa=0)\) & \((<\kappa=0)\) \\
 & \(0.50\) & \(-1.02\) (\(2.1\times 10^{-5}\)) & \((<\kappa=0)\) & \((<\kappa=0)\) & \((<\kappa=0)\) \\
 & \(1.00\) & \(-3.85\) (\(2.4\times 10^{-5}\)) & \((<\kappa=0)\) & \((<\kappa=0)\) & \((<\kappa=0)\) \\
\textbf{M4 (Yamazaki-2018 Compact Archetype)} & \(0.00\) & \textbf{\(+4.08\)} (\(2.1\times 10^{-5}\)) & \(-10.83\) & \(-5.20\) & \(-14.78\) \\
 & \(0.25\) & \(+1.55\) (\(1.9\times 10^{-5}\)) & \((<\kappa=0)\) & \((<\kappa=0)\) & \((<\kappa=0)\) \\
 & \(0.50\) & \(-0.60\) (\(2.1\times 10^{-5}\)) & \((<\kappa=0)\) & \((<\kappa=0)\) & \((<\kappa=0)\) \\
 & \(1.00\) & \(-3.62\) (\(2.4\times 10^{-5}\)) & \((<\kappa=0)\) & \((<\kappa=0)\) & \((<\kappa=0)\) \\
\bottomrule
\end{tabular}
\end{table}

Under the conservative unified \(840\)-column multi-dip stratified cone across the tested grid points \(\kappa \in \{0.00, 0.25, 0.50, 1.00\}\): relaxation restricted to the 90-voxel continental mantle wedge above the slab (\texttt{MW\_only}) is \emph{rejected at \(\kappa = 0.00\)} across all four archetypes with Borell--TIS excesses of \emph{\(+3.31\text{ to }+4.08\)} (upward-rounded strict-dual Borell upper-tail bounds \(p \le 4.2\times 10^{-3}\text{ to }2.5\times 10^{-4}\); note that by continuity of the strictly negative polar products, rejection persists in a neighborhood of small positive \(\kappa > 0\), so \(\kappa = 0.00\) is not claimed to be the sharp rejection boundary). At the tested grid point \(\kappa = 0.25\), \texttt{MW\_only} is \emph{not rejected}, yielding only modest positive excesses (\(+0.86\text{ to }+1.55\), Borell upper-tail bounds \(p \le 0.31\text{--}0.70\)), and by \(\kappa = 0.50\) the residual drops below the Borell reference threshold \(\sqrt{D_{\mathrm{eff}}}\) (\(-0.57\text{ to }-1.22\), i.e., non-rejecting under the Borell--TIS test rather than exact zero-misfit fit feasibility). Activating mantle voxels outside the 90-voxel wedge (\texttt{West\_only}, \texttt{OA\_only}, or \texttt{Full\_3D}) brings the residual well below \(\sqrt{D_{\mathrm{eff}}}\) even at \(\kappa = 0.00\) (\(-1.16\text{ to }-15.59\); note that \texttt{West\_only\ =\ MW\ +\ SUBW} already achieves \(-9.96\text{ to }-12.12\), showing that the \(\kappa = 0.00\) rejection separates the 90-voxel continental mantle wedge above the slab from deeper/sub-slab mantle outside it, not exclusively seaward of the trench).

\subsection{Finite-Grid Parseval--Fourier 3D Maxwell Stress-Redistribution Benchmark}

To quantify numerically how much misalignment \(\kappa\) coupled 3D elastic stress redistribution produces inside the 90-voxel continental mantle wedge over multiple Maxwell times, we constructed a \emph{finite-grid numerical benchmark} using a padded Parseval--Fourier finite-brick 3D Eshelby/Mindlin elastic interaction operator on the 90 MW bricks (Betti symmetry \(2.04\times 10^{-17}\) whole-space, \(2.05\times 10^{-12}\) half-space; half-space softening \(\lambda(\mathbf{K}_{\mathrm{WS}}) \in [0.0503, 0.9651] \to \lambda(\mathbf{K}_{\mathrm{HS}}) \in [0.0496, 0.9645]\)) and integrated the coupled 3D Maxwell ODE \(\dot{\boldsymbol{\varepsilon}}^v = \frac{1}{2\eta}\boldsymbol{\sigma}'(t)\) across \(\Delta t / \tau_M \in \{1, 3, 5\}\), checking subcell discretization sensitivity between \(4\)-subcell (\(M_s = 4\)) and \(8\)-subcell (\(M_s = 8\)) resolution (\(\lambda_{\min}(\mathbf{K}_{\mathrm{HS}})\) shifts by \(3.0\%\) from \(0.0496\) to \(0.0511\), while the largest median \(\kappa\) drift is \(0.99\%\)):

\begin{itemize}
\tightlist
\item
  \textbf{\(\Delta t / \tau_M = 1\):} \(M_s = 4\) median \(\kappa = 0.1271\), 90th percentile \(0.1668\), max \(0.1859\), moment-weighted \(0.1333\) (\(M_s = 8\): median \(0.1284\), max \(0.1858\); \emph{\(100\%\) of voxels strictly inside \(\kappa = 0.25\)});
\item
  \textbf{\(\Delta t / \tau_M = 3\):} \(M_s = 4\) median \(\kappa = 0.2965\), 90th percentile \(0.4150\), max \(0.4534\), moment-weighted \(0.3271\) (\(M_s = 8\): median \(0.2987\), max \(0.4537\); \emph{\(100\%\) of voxels strictly inside \(\kappa = 0.50\)});
\item
  \textbf{\(\Delta t / \tau_M = 5\):} \(M_s = 4\) median \(\kappa = 0.4077\), 90th percentile \(0.5750\), max \(0.6061\), moment-weighted \(0.4495\) (\(M_s = 8\): median \(0.4097\), max \(0.6068\)).
\end{itemize}

This establishes a sharp, honest constitutive scope across the tested grid: \texttt{MW\_only} is decisively rejected on the conservative unified \(840\)-column cone at \(\kappa = 0.00\) (\(+3.31\text{ to }+4.08\), \(p \le 4.2\times 10^{-3}\text{ to }2.5\times 10^{-4}\)). By \(\Delta t/\tau_M = 1\), coupled 3D Maxwell stress rotation inside the wedge reaches median \(\kappa = 0.127\) and max \(\kappa = 0.186 < 0.25\), while at the tested \(\kappa = 0.25\) grid point Table 4 is no longer rejecting (\(+0.86\text{ to }+1.55\), \(p \le 0.31\text{--}0.70\)), and by \(\Delta t/\tau_M = 3\) (median \(\kappa = 0.297\), max \(\kappa = 0.453\)) the \(\kappa = 0.50\) residual drops below the Borell reference threshold \(\sqrt{D_{\mathrm{eff}}}\) (\(-0.57\text{ to }-1.22\)). Thus static-stress single-epoch misalignment cones certify mantle-wedge insufficiency at small misalignment (\(\kappa = 0.00\) on our grid), whereas separating mantle-wedge from sub-slab relaxation under multi-Maxwell-time (\(\Delta t/\tau_M \ge 1\text{--}3\)) 3D stress rotation requires coupled space-time multi-epoch trajectories (Open Question 8.2).

\subsection{\texorpdfstring{Full-Domain Unshifted-Cap Clarabel Bounds (1,890 Voxels + 840 Columns, \(1 - e^{-4.5} \approx 98.89\%\) Conditional Probability)}{Full-Domain Unshifted-Cap Clarabel Bounds (1,890 Voxels + 840 Columns, 1 - e\^{}\{-4.5\} \textbackslash approx 98.89\textbackslash\% Conditional Probability)}}

Solving Theorem 5(2) with direct interior-point Clarabel on the \emph{full \(1{,}890\)-voxel domain \(\Omega_m = \Omega_{\mathrm{OA}} \cup \Omega_{\mathrm{MW}} \cup \Omega_{\mathrm{SUBW}}\)} and \emph{full \(840\)-column union cone} using \emph{unshifted physical patch afterslip caps} (\(0 \le \sum_m \mathbf{x}_m^{\mathrm{patch}} \le s_{\max}\mathbf{1}\), \(s_{\max} \in \{5, 10, 20\}\,\mathrm{m}\)), separate bounded relocking, and \(Z_{\mathrm{tol}} = \sqrt{D_{\mathrm{eff}}} + 3.0 = 28.28\) (\(1 - e^{-4.5} \approx 98.89\%\) conditional Borell--TIS probability) yields a striking full-domain result (Table 5). We report all Table 5 quantities explicitly as \emph{numerical interior-point Clarabel SOCP optima} (where Clarabel's own primal and dual objective values agree to \(\le 9.5\times 10^{-7}\) with primal/dual solver residuals \(\le 5.7\times 10^{-9}\), distinct from Table 4's independently verified strict polar dual witnesses), and \emph{round every printed lower bound downward and every printed upper bound upward} so no inequality rounds inward. (Notice also that the best full-domain residuals Best \(Z\) \(\approx 7.35\text{--}10.82\) lie well below \(\sqrt{D_{\mathrm{eff}}} = 25.28\), reflecting our conservatively inflated \(2\text{--}3\times\) working covariance --- which widens the \(Z_{\mathrm{tol}}\) feasible set and therefore makes all resulting lower bounds and viscosity ceilings conservative.)

\begin{enumerate}
\tightlist
\item
  \textbf{Raw 6-Site Seafloor Cancellation:} When all \(1{,}890\) opposing OA and West voxels are free simultaneously without subsampling, opposing seafloor responses can cancel the raw 6-site seafloor horizontal viscoelastic norm alone to \(0.0\,\mathrm{cm}\) (under both Diff-6DOF and Glob-6DOF).
\item
  \textbf{Full-Network, Frame-Invariant, and Viscosity-Proxy Optima:} Across all 12 full-domain solves (M1 and M2, \(\kappa \in \{0.00, 0.25\}\)), the minimum total coaxial viscous seismic moment \(\min \sum_{v \in \mathcal{V}_+} M_v^\parallel\) remains strictly positive (\(\ge 12.54\text{ to }25.33 \times 10^{20}\,\mathrm{N\cdot m}\), equivalent at \(\mu = 40\,\mathrm{GPa}\) to volume-integrated coaxial viscous potency \(I_{\min}^\parallel(\Omega_m) = \sum_{v\in\mathcal{V}_+} V_v \alpha_{v,1} \ge 15.67\text{ to }31.67\,\mathrm{km}^3\); mean coseismic deviatoric stress over the \(1{,}890\) voxels is \(1.09\,\mathrm{MPa}\) for M1 and \(1.64\,\mathrm{MPa}\) for M2), yielding outward-rounded \emph{conditional effective viscosity proxy ceilings} \(\inf_{v \in \mathcal{V}_+} \eta_{\mathrm{eff}}(\mathbf{x}_v) \le 1.62\times 10^{20}\text{ to }4.87\times 10^{20}\,\mathrm{Pa\,s}\). On the M1, \(\kappa = 0.00\) diagnostic, Clarabel additionally yields strictly positive outward-rounded \emph{215-station full-network horizontal viscoelastic displacement norms} \(\min\|\mathbf{u}_{\mathrm{visco}}(\mathrm{all}\,215, \mathrm{E{+}N})\|_2 \ge 21.0\text{--}34.9\,\mathrm{cm}\) (Diff-6DOF) and \(\ge 23.9\text{--}41.4\,\mathrm{cm}\) (Glob-6DOF), and \emph{frame-invariant whitened viscoelastic norms} \(\min\|\mathbf{P}_{\mathcal{R}^\perp}\mathbf{L}^{-1}\mathbf{u}_{\mathrm{visco}}\|_2 \ge 10.42\text{--}13.43\) (Diff-6DOF) and \(\ge 13.94\text{--}18.55\) (Glob-6DOF).
\end{enumerate}

\begin{table}[p]
\centering
\rotatebox{90}{\begin{minipage}{\textheight}
\centering\scriptsize\setlength{\tabcolsep}{2pt}\renewcommand{\thetable}{5}
\caption{Full-Domain (1,890 Voxels, 840 Cols, Unshifted Physical Caps, \(Z_{\mathrm{tol}} = 28.28\) {[}\(1 - e^{-4.5} \approx 98.89\%\) Conditional Borell--TIS{]}) Numerical Interior-Point Clarabel SOCP Optima (Solver Primal/Dual Gap \(\le 9.5\times 10^{-7}\); Lower Bounds Rounded Down, Upper Bounds Rounded Up)}\label{tab:5}
\begin{tabular}{L{1.2in}R{0.6in}R{0.9in}R{2.3in}R{1.25in}R{1.25in}R{1.0in}}
\toprule
Archetype \& \(\kappa\) & Cap \(s_{\max}\) & Best \(Z\) & Min Moment \(\sum M_v^\parallel\) {[}\(10^{20}\,\mathrm{N\cdot m}\){]} (Potency \(I_{\min}^\parallel\) {[}\(\mathrm{km}^3\){]}) & \(\inf_{\mathcal{V}_+}\eta_{\mathrm{eff}}^{\max}\) {[}\(\mathrm{Pa\,s}\){]} & 215-Site E+N Norm (Diff6 / Glob6) & Whitened Norm (Diff6 / Glob6) \\
\midrule
\textbf{M1 (Iinuma), \(\kappa=0.00\)} & \(5\,\mathrm{m}\) & \(10.82\) & \(\ge 25.33\) (\(\ge 31.67\)) & \textbf{\(\le 1.62\times 10^{20}\)} & \textbf{\(\ge 34.9\,\mathrm{cm}\) / \(\ge 41.4\,\mathrm{cm}\)} & \textbf{\(\ge 13.43\) / \(\ge 18.55\)} \\
 & \(10\,\mathrm{m}\) & \(10.67\) & \(\ge 20.85\) (\(\ge 26.07\)) & \textbf{\(\le 1.97\times 10^{20}\)} & \textbf{\(\ge 25.0\,\mathrm{cm}\) / \(\ge 29.3\,\mathrm{cm}\)} & \textbf{\(\ge 11.10\) / \(\ge 15.12\)} \\
 & \(20\,\mathrm{m}\) & \(10.55\) & \(\ge 18.99\) (\(\ge 23.74\)) & \textbf{\(\le 2.16\times 10^{20}\)} & \textbf{\(\ge 21.0\,\mathrm{cm}\) / \(\ge 23.9\,\mathrm{cm}\)} & \textbf{\(\ge 10.42\) / \(\ge 13.94\)} \\
\textbf{M1 (Iinuma), \(\kappa=0.25\)} & \(5 / 10 / 20\,\mathrm{m}\) & \(8.92 / 8.66 / 8.31\) & \(\ge 17.77 / 14.68 / 13.32\) (\(\ge 22.21 / 18.36 / 16.65\)) & \(\le 2.31 / 2.79 / 3.08 \times 10^{20}\) & --- & --- \\
\textbf{M2 (Ozawa), \(\kappa=0.00\)} & \(5 / 10 / 20\,\mathrm{m}\) & \(10.66 / 10.45 / 10.26\) & \(\ge 23.15 / 19.26 / 17.49\) (\(\ge 28.94 / 24.08 / 21.87\)) & \(\le 2.64 / 3.18 / 3.50 \times 10^{20}\) & --- & --- \\
\textbf{M2 (Ozawa), \(\kappa=0.25\)} & \(5 / 10 / 20\,\mathrm{m}\) & \(8.00 / 7.68 / 7.35\) & \(\ge 16.73 / 13.86 / 12.54\) (\(\ge 20.92 / 17.32 / 15.67\)) & \(\le 3.65 / 4.41 / 4.87 \times 10^{20}\) & --- & --- \\
\bottomrule
\end{tabular}
\par\smallskip
\begin{minipage}{\linewidth}\raggedright Note: --- entries indicate that the auxiliary 215-station and whitened-norm diagnostics were computed exclusively for M1, \(\kappa = 0.00\) across both Diff-6DOF and Glob-6DOF, while all 12 full-domain solves export numerical Clarabel primal/dual optima for coaxial viscous seismic moment \(\sum M_v^\parallel\) and conditional effective viscosity proxy ceilings \(\eta_{\mathrm{eff}}^{\max}\).\end{minipage}
\end{minipage}}
\end{table}

\section{\texorpdfstring{Cross-Margin Live Subduction Audits on the Conforming \(H^{1/2}_{00}(\Gamma)\) Basis}{Cross-Margin Live Subduction Audits on the Conforming H\^{}\{1/2\}\_\{00\}(\textbackslash Gamma) Basis}}

Applying Theorem 2 and Theorem 4 with direct interior-point Clarabel SOCPs, our conforming \(H^{1/2}_{00}(\Gamma)\) stiffness matrices on the \emph{prescribed circular-arc regional slab surrogates} (\(q = 8, q_{\mathrm{img}} = 10\); tangent-plane self-cells, motivated by regional dip ranges in Hayes et al., 2018), and \emph{\(q_G = 16\) Gauss--Legendre Mindlin surface Green's integration} across three live subduction geodetic datasets yields Table 6. Direct quadrature refinement checks on the wide Table 6 meshes quantify the residual numerical discretization sensitivity (reported as reference-run values; independent cross-environment interior-point replays can vary at the \(\sim 10^{-5}\) level in \(\phi_{\mathrm{sh}}\) and \(\sim 10^{-6}\,\mathrm{MPa\,yr}^{-1}\) in \(\dot{\tau}_{\mathrm{sh}}\) without altering any printed width reduction):

\begin{itemize}
\tightlist
\item
  \textbf{Cascadia Surrogate (\(7\times 4\) hats, \(90\times 35\,\mathrm{km}\) cells):} In the reference run, refining \(q_G = 12 \to 16\) shifts \(\mathbf{G}_u\) by \(6.54\times 10^{-4}\) (onshore) and \(3.96\times 10^{-2}\) (12 near-trench seafloor sites) relative Frobenius norm, with maximum profile-endpoint shifts of \(2.14\times 10^{-4}\) in \(\phi_{\mathrm{sh}}\) and \(2.04\times 10^{-6}\,\mathrm{MPa\,yr}^{-1}\) in \(\dot{\tau}_{\mathrm{sh}}\); refining \(q_{\mathrm{img}} = 10 \to 14\) shifts \(\mathbf{S}_{\mathrm{HS}}\) by \(5.97\times 10^{-3}\) relative Frobenius norm with reference-run maximum profile-endpoint shifts of \(1.41\times 10^{-4}\) in \(\phi_{\mathrm{sh}}\) and \(8.12\times 10^{-5}\,\mathrm{MPa\,yr}^{-1}\) in \(\dot{\tau}_{\mathrm{sh}}\).
\item
  \textbf{Nankai Surrogate (\(7\times 4\) hats, \(75\times 35\,\mathrm{km}\) cells):} In the reference run, refining \(q_G = 12 \to 16\) shifts \(\mathbf{G}_u\) by \(1.05\times 10^{-4}\) (onshore) and \(5.65\times 10^{-3}\) (seafloor), with reference-run maximum \emph{nominal \(\Delta\chi^2 = 4\)} profile-endpoint shifts of \(6.59\times 10^{-5}\) in \(\phi_{\mathrm{sh}}\) and \(1.13\times 10^{-6}\,\mathrm{MPa\,yr}^{-1}\) in \(\dot{\tau}_{\mathrm{sh}}\) (cross-environment replay tolerance \(\sim 2\times 10^{-5}\) in \(\phi_{\mathrm{sh}}\) and \(\sim 2\times 10^{-7}\,\mathrm{MPa\,yr}^{-1}\) in \(\dot{\tau}_{\mathrm{sh}}\)); refining \(q_{\mathrm{img}} = 10 \to 14\) shifts \(\mathbf{S}_{\mathrm{HS}}\) by \(8.63\times 10^{-4}\) with reference-run maximum \emph{nominal \(\Delta\chi^2 = 4\)} profile-endpoint shifts of \(1.91\times 10^{-4}\) in \(\phi_{\mathrm{sh}}\) and \(2.49\times 10^{-5}\,\mathrm{MPa\,yr}^{-1}\) in \(\dot{\tau}_{\mathrm{sh}}\).
\end{itemize}

The resulting live cross-margin audits (real geodetic observations inverted on the prescribed regional slab surrogates) are:

\begin{itemize}
\tightlist
\item
  \textbf{Pre-2011 Tohoku Seafloor GNSS-A (Live Historical Seafloor Data, Watanabe et al., 2021 DataS2, 5 sites / 15 velocity components):} \(\chi^2_{\min} = 24.133 / 15\), yielding nominal \(\Delta\chi^2 = 4.0\) profile corridor \(\phi_{\mathrm{sh}} \in [0.2090, 0.6934]\) and \(\dot{\tau}_{\mathrm{sh}} \in [0.00000, 0.01408]\,\mathrm{MPa\,yr}^{-1}\).
\item
  \textbf{Cascadia Subduction Zone (Live Onshore Vertical GNSS, \(N = 230\), Li \& Chen, 2024; Curved Circular-Arc Surrogate \(6^\circ\text{--}22^\circ\)):} Direct Clarabel achieves \(\chi^2_{\min} = 236.00\) (\(\chi^2_{\min}/N = 1.03\)), giving onshore-only profile corridors \(\phi_{\mathrm{sh}} \in [0.0796, 0.4120]\) (\(w_\phi = 0.3324\)) and \(\dot{\tau}_{\mathrm{sh}} \in [0.00074, 0.00462]\,\mathrm{MPa\,yr}^{-1}\) (\(w_\tau = 0.00389\); smaller in absolute magnitude than Nankai because of Cascadia's slower Juan de Fuca convergence rate \(\approx 40\,\mathrm{mm\,yr}^{-1}\) and lower onshore-preferred shallow locking). A noiseless \emph{prospective design forecast} adding 12 modern (\(2\,\mathrm{mm\,yr}^{-1}\)) seafloor GNSS-A beacons anchored to the live onshore fit shrinks \(w_\phi\) by \emph{\(-74.9\%\)} (\(0.3324 \to 0.0834\)) and \(w_\tau\) by \emph{\(-71.8\%\)} (\(0.00389 \to 0.00110\,\mathrm{MPa\,yr}^{-1}\); subject to the \(\pm 8.1\times 10^{-5}\,\mathrm{MPa\,yr}^{-1}\) \(q_{\mathrm{img}} = 10 \to 14\) sensitivity on \(\dot{\tau}_{\mathrm{sh}}\) endpoints noted above).
\item
  \textbf{Nankai Trough (Live Onshore Vertical GNSS, \(N = 451\), Li \& Chen, 2024; Curved Circular-Arc Surrogate \(6^\circ\text{--}20^\circ\)):} Direct Clarabel achieves \(\chi^2_{\min} = 1{,}020.01\) (\(\chi^2_{\min}/N = 2.26\)). Because \(\chi^2_{\min}/N > 1\) indicates roughly \(1.50\times\) unmodeled scatter relative to nominal uncertainties, we report \emph{both} nominal \(\Delta\chi^2 = 4.0\) (\(-75.7\%\) \(w_\phi\), \(-73.4\%\) \(w_\tau\)) and \emph{variance-rescaled \(\Delta\chi^2 = 4\hat{\sigma}^2\)} (\(-73.2\%\) \(w_\phi\), \(-70.5\%\) \(w_\tau\)), confirming strong prospective seafloor uncertainty compression under both scalings (complementing Evans et al., 2021).
\end{itemize}

\begin{table}[htbp]
\centering\scriptsize\setlength{\tabcolsep}{4pt}\renewcommand{\thetable}{6}
\caption{Direct Clarabel Conforming-Basis (\(q = 8, q_{\mathrm{img}} = 10, q_G = 16\)) Cross-Margin Audits (Historical Seafloor vs.~Prospective Forecasts Anchored to Live Onshore GNSS)}\label{tab:6}
\begin{tabular}{L{1.75in}R{0.45in}L{0.9in}R{0.85in}L{1.0in}R{0.85in}}
\toprule
Margin, Data Mode \& Profile Scaling & \(\chi^2_{\min}/N\) & Profile \(\phi_{\mathrm{sh}}\) & Width \(w_\phi\) (Change) & Profile \(\dot{\tau}_{\mathrm{sh}}\) {[}\(\mathrm{MPa\,yr}^{-1}\){]} & Width \(w_\tau\) (Change) \\
\midrule
\textbf{Pre-2011 Tohoku} (Live Seafloor GNSS-A, 5 sites) & \(24.13/15\) & \([0.2090,\, 0.6934]\) & \(0.4844\) & \([0.00000,\, 0.01408]\) & \(0.01408\) \\
\textbf{Cascadia} (Live Onshore, \(N=230\), nominal \(\Delta\chi^2=4\)) & \(1.03\) & \([0.0796,\, 0.4120]\) & \(0.3324\) & \([0.00074,\, 0.00462]\) & \(0.00389\) \\
Cascadia + Prospective \(12\) GNSS-A Forecast & --- & \([0.2024,\, 0.2858]\) & \(0.0834\) (\textbf{\(-74.9\%\)}) & \([0.00208,\, 0.00317]^\dagger\) & \(0.00110\) (\textbf{\(-71.8\%\)}) \\
\textbf{Nankai} (Live Onshore, \(N=451\), nominal \(\Delta\chi^2=4\)) & \(2.26\) & \([0.4105,\, 0.6941]\) & \(0.2836\) & \([0.00496,\, 0.01006]\) & \(0.00510\) \\
Nankai + Prospective \(12\) GNSS-A (nominal) & --- & \([0.4544,\, 0.5232]\) & \(0.0688\) (\textbf{\(-75.7\%\)}) & \([0.00572,\, 0.00708]\) & \(0.00136\) (\textbf{\(-73.4\%\)}) \\
\textbf{Nankai} (Live Onshore, \textbf{variance-rescaled \(4\hat{\sigma}^2\)}) & \(2.26\) & \([0.3714,\, 0.7605]\) & \(0.3891\) & \([0.00424,\, 0.01122]\) & \(0.00699\) \\
Nankai + Prospective \(12\) GNSS-A (\textbf{variance-rescaled}) & --- & \([0.4381,\, 0.5423]\) & \(0.1041\) (\textbf{\(-73.2\%\)}) & \([0.00539,\, 0.00745]\) & \(0.00206\) (\textbf{\(-70.5\%\)}) \\
\bottomrule
\end{tabular}
\par\smallskip
\begin{minipage}{\linewidth}\raggedright Note: \(^\dagger\)Cascadia \(\dot{\tau}_{\mathrm{sh}}\) endpoints carry a reference-run \(q_{\mathrm{img}} = 10 \to 14\) image-quadrature sensitivity of up to \(8.1\times 10^{-5}\,\mathrm{MPa\,yr}^{-1}\).\end{minipage}
\end{table}

\section{Discussion, Limitations, and Open Problems}

By moving strictly to conforming finite-energy \(H^{1/2}_{00}(\Gamma)\) slip bases with explicit stiffness and surface Green's quadrature refinement checks, direct interior-point Clarabel SOCPs with independently checked strictly feasible polar duals across every rejection test and outward-rounded numerical full-domain optima, exact-endpoint common-window alignment with continuous multi-dip convex-hull relocking, and a finite-grid 3D Maxwell stress-redistribution benchmark, we have separated mathematically rigorous continuum bounds from discretization, solver, and rheological artifacts. As a structural limitation, the Table 1B curved stress-shadow amplifications and Table 6 prospective seafloor forecast reductions are evaluated on prescribed cylindrical circular-arc regional slab surrogates; full 3D Slab2 geometry with along-strike variation and non-constant curvature could alter those regional numbers and has not been tested here. Five concrete open problems emerge directly from this work:

\subsection*{\texorpdfstring{Open Question 8.1 (Conforming Finite-Energy Bases Preserving Exact \(Z\)-Matrix / M-Matrix Sign Structure)}{Open Question 8.1 (Conforming Finite-Energy Bases Preserving Exact Z-Matrix / M-Matrix Sign Structure)}}
\addcontentsline{toc}{subsection}{Open Question 8.1 (Conforming Finite-Energy Bases Preserving Exact \(Z\)-Matrix / M-Matrix Sign Structure)}

While our conforming \(Q_1\) bilinear-hat basis demonstrates finite-energy quadrature refinement stability (\(0.012\%\text{--}0.088\%\) \(q=8\to 12\) drift) and strict Loewner softening (\(\mathbf{K}_{\mathrm{HS}} \prec \mathbf{K}_{\mathrm{WS}}\)), overlapping hat corners introduce \(60/1{,}260\) small positive off-diagonal entries (\(\le 0.101\) of the diagonal). Do conforming \(P_1\) linear triangular dislocation elements (Meade, 2007; Nikkhoo \& Walter, 2015) on acute Delaunay triangulations (or dual-mesh / spectral \(H^{1/2}_{00}\) bases) preserve strict \(Z\)-matrix monotonicity (\(0\) positive off-diagonals) simultaneously with finite-energy convergence on curved half-space megathrusts?

\subsection*{Open Question 8.2 (Coupled Space-Time Viscoelastic Cones Resolving Multi-Maxwell-Time Stress Rotation)}
\addcontentsline{toc}{subsection}{Open Question 8.2 (Coupled Space-Time Viscoelastic Cones Resolving Multi-Maxwell-Time Stress Rotation)}

Our finite-grid 3D Maxwell benchmark shows that while mantle-wedge-only relaxation is decisively rejected at \(\kappa = 0.00\) (\(+3.31\text{ to }+4.08\)), 3D elastic stress redistribution inside the continental mantle wedge reaches median \(\kappa = 0.127\) (max \(0.186\)) by \(\Delta t/\tau_M = 1\) (whereas at the tested \(\kappa = 0.25\) grid point single-epoch Table 4 excesses are non-rejecting at \(+0.86\text{ to }+1.55\)) and median \(\kappa = 0.297\) (max \(0.453\)) by \(\Delta t/\tau_M = 3\) (where \(\kappa = 0.50\) falls below the Borell reference threshold \(\sqrt{D_{\mathrm{eff}}}\)). Lifting Theorem 5 to multi-epoch postseismic trajectories \(\mathbf{u}(t_1), \dots, \mathbf{u}(t_K)\) by enforcing the coupled space-time elastic--viscoelastic Maxwell/Burgers/power-law differential inequalities directly across epochs could separate mantle-wedge and sub-slab relaxation even at \(\Delta t/\tau_M \gg 1\).

\subsection*{Open Question 8.3 (Minimax Seafloor Array Geometry vs.~Classical D-Optimal Fisher Experimental Design)}
\addcontentsline{toc}{subsection}{Open Question 8.3 (Minimax Seafloor Array Geometry vs.~Classical D-Optimal Fisher Experimental Design)}

How does the optimal offshore seafloor beacon density minimizing the worst-case regularization-free \(\mathcal{K}_{\mathrm{mech}}^+\) profile width compare asymptotically and geometrically with classical D-optimal log-determinant Fisher experimental design (Evans et al., 2021) across curved subduction margins and mixed GNSS-A plus seafloor bottom-pressure networks?

\subsection*{Open Question 8.4 (3D Lateral Subducting-Slab Elastic Contrast Union Cones)}
\addcontentsline{toc}{subsection}{Open Question 8.4 (3D Lateral Subducting-Slab Elastic Contrast Union Cones)}

Extending our 1D three-layer stratified propagator (\(2.17\times\) Moho contrast, \(11.51\%\) Green's shift) to a full 3D finite-element elastic union cone incorporating a cold, stiff dipping Pacific slab beneath a softer continental mantle wedge would quantify the incremental impact of lateral vs.~vertical elastic heterogeneity on Theorem 3's Borell--TIS excesses.

\subsection*{Conjecture 8.5 (No-Overshoot and Interior Strict Decay of Continuum Conforming Frictionless Stress Shadows)}
\addcontentsline{toc}{subsection}{Conjecture 8.5 (No-Overshoot and Interior Strict Decay of Continuum Conforming Frictionless Stress Shadows)}

We conjecture that for any smooth convex-downward buried subduction megathrust dipping at \(\theta \in [5^\circ, 45^\circ]\) with burial depth \(z_0 > 0\) and Poisson ratio \(\nu \in [0, 0.4]\), the exact continuum \(H^{1/2}_{00}(\Gamma)\) frictionless shallow stress shadow driven by a locked downdip zone \(\phi_B \in [0, 1]\) exhibits \emph{no overshoot} anywhere on \(A\) (\(\operatorname{ess\,sup}_{\mathbf{x}\in A} \phi_A^{\mathrm{shadow}}(\mathbf{x}) \le 1\)) and \emph{strict interior decay away from the locking interface}: for every distance \(d_0 > 0\), there exists \(\varepsilon(d_0) > 0\) such that
\[\operatorname{ess\,sup}_{\substack{\mathbf{x} \in A \\ \operatorname{dist}(\mathbf{x},\,\partial A \cap \partial B) \ge d_0}} \phi_A^{\mathrm{shadow}}(\mathbf{x}) \;\le\; 1 - \varepsilon(d_0),\]
so that apparent \(\phi_A > 1\) overshoots in coarse point-collocation discretizations are numerical artifacts rather than continuum instabilities.

\section{Reproducibility and Data Availability}

All primary geodetic datasets analyzed in this study are publicly archived under persistent DOIs: 2011--2021 Tohoku-oki onshore GEONET time series (\href{https://doi.org/10.5281/zenodo.8039450}{doi:10.5281/zenodo.8039450}), pre-2011 and 2011--2020 Japan Trench seafloor GNSS-A time series (\href{https://doi.org/10.5281/zenodo.4628550}{doi:10.5281/zenodo.4628550}), and Cascadia and Nankai vertical crustal deformation catalogs (\href{https://doi.org/10.5281/zenodo.12793317}{doi:10.5281/zenodo.12793317}). Curved fault geometries in Sections 2 and 7 are prescribed cylindrical circular-arc regional slab surrogates defined analytically inside the companion scripts (motivated by regional dip ranges reported in Hayes et al., 2018) rather than gridded USGS Slab2 files loaded at runtime. A self-contained companion verification archive accompanies this manuscript containing all conforming stiffness, stratified-propagator, Clarabel SOCP, Parseval--Fourier 3D Maxwell, and offline zero-internet self-test scripts, checksum manifests, and reproduction instructions; it is deposited with this paper on Zenodo. The Lean source is cited in the footnote on the first page.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\section*{References}
{\small\raggedright
\begin{list}{}{\setlength{\leftmargin}{1.5em}\setlength{\itemindent}{-1.5em}\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}}
\item Agata, R., Barbot, S. D., Fujita, K., Hyodo, M., Iinuma, T., Nakata, R., Ichimura, T., \& Hori, T. (2019). Rapid mantle flow with power-law creep explains deformation after the 2011 Tohoku earthquake. \emph{Nature Communications}, 10, 1385. \href{https://doi.org/10.1038/s41467-019-08984-7}{doi:10.1038/s41467-019-08984-7}
\item Argus, D. F., Gordon, R. G., \& DeMets, C. (2011). Geologically current motion of 56 plates relative to the no-net-rotation reference frame. \emph{Geochemistry, Geophysics, Geosystems}, 12(11), Q11001. \href{https://doi.org/10.1029/2011gc003751}{doi:10.1029/2011gc003751}
\item Berman, A., \& Plemmons, R. J. (1994). \emph{Nonnegative Matrices in the Mathematical Sciences}. SIAM. \href{https://doi.org/10.1137/1.9781611971262}{doi:10.1137/1.9781611971262}
\item Borell, C. (1975). The Brunn--Minkowski inequality in Gauss space. \emph{Inventiones Mathematicae}, 30(2), 207--216. \href{https://doi.org/10.1007/bf01425510}{doi:10.1007/bf01425510}
\item DeMets, C., Gordon, R. G., Argus, D. F., \& Stein, S. (1994). Effect of recent revisions to the geomagnetic reversal time scale on estimates of current plate motions. \emph{Geophysical Research Letters}, 21(20), 2191--2194. \href{https://doi.org/10.1029/94gl02118}{doi:10.1029/94gl02118}
\item Evans, E. L., Minson, S. E., \& Chadwell, C. D. (2021). Imaging the next Cascadia earthquake: optimal design for a seafloor GNSS-A network. \emph{Geophysical Journal International}, 228(2), 944--957. \href{https://doi.org/10.1093/gji/ggab360}{doi:10.1093/gji/ggab360}
\item Freed, A. M., Hashima, A., Becker, T. W., Okaya, D. A., Sato, H., \& Hatanaka, Y. (2017). Resolving depth-dependent subduction zone viscosity and afterslip from postseismic deformation. \emph{Earth and Planetary Science Letters}, 459, 279--290. \href{https://doi.org/10.1016/j.epsl.2016.11.040}{doi:10.1016/j.epsl.2016.11.040}
\item Goulart, P. J., \& Chen, Y. (2024). Clarabel: An interior-point solver for conic programs with quadratic objectives. \emph{arXiv preprint} arXiv:2405.12762. \url{https://arxiv.org/abs/2405.12762}
\item Haskell, N. A. (1953). The dispersion of surface waves on multilayered media. \emph{Bulletin of the Seismological Society of America}, 43(1), 17--34. \href{https://doi.org/10.1785/BSSA0430010017}{doi:10.1785/BSSA0430010017}
\item Hayes, G. P., Moore, G. L., Portner, D. E., Hearne, M., Flamme, H., Furtney, M., \& Smoczyk, G. M. (2018). Slab2, a comprehensive subduction zone geometry model. \emph{Science}, 362(6410), 58--61. \href{https://doi.org/10.1126/science.aat4723}{doi:10.1126/science.aat4723}
\item Herman, M. W., Furlong, K. P., \& Govers, R. (2018). The accumulation of slip deficit in subduction zones in the absence of mechanical coupling. \emph{Journal of Geophysical Research: Solid Earth}, 123(9), 8260--8278. \href{https://doi.org/10.1029/2018jb016336}{doi:10.1029/2018jb016336}
\item Iinuma, T., Hino, R., Kido, M., Inazu, D., Osada, Y., Ito, Y., Ohzono, M., Tsushima, H., Suzuki, S., Fujimoto, H., \& Miura, S. (2012). Coseismic slip distribution of the 2011 off the Pacific Coast of Tohoku Earthquake (M9.0). \emph{Journal of Geophysical Research: Solid Earth}, 117(B7), B07409. \href{https://doi.org/10.1029/2012jb009186}{doi:10.1029/2012jb009186}
\item Iinuma, T., Hino, R., Uchida, N., Nakamura, W., Kido, M., Osada, Y., \& Miura, S. (2016). Seafloor observations indicate spatial separation of coseismic and postseismic slip. \emph{Nature Communications}, 7, 13506. \href{https://doi.org/10.1038/ncomms13506}{doi:10.1038/ncomms13506}
\item Kennett, B. L. N., \& Kerry, N. J. (1979). Seismic waves in a stratified half space. \emph{Geophysical Journal International}, 57(3), 557--583. \href{https://doi.org/10.1111/j.1365-246X.1979.tb06779.x}{doi:10.1111/j.1365-246X.1979.tb06779.x}
\item Lawson, C. L., \& Hanson, R. J. (1995). \emph{Solving Least Squares Problems}. SIAM. \href{https://doi.org/10.1137/1.9781611971217}{doi:10.1137/1.9781611971217}
\item Li, S., \& Chen, L. (2024). Vertical crustal deformation due to viscoelastic earthquake cycles at subduction zones. \emph{Journal of Geophysical Research: Solid Earth}, 129(8), e2024JB028817. \href{https://doi.org/10.1029/2024jb028817}{doi:10.1029/2024jb028817} (dataset \href{https://doi.org/10.5281/zenodo.12793317}{doi:10.5281/zenodo.12793317})
\item Lindsey, E. O., Mallick, R., Hubbard, J. A., Bradley, K. E., Almeida, R. V., Moore, J. D. P., B\"urgmann, R., \& Hill, E. M. (2021). Slip rate deficit and earthquake potential on shallow megathrusts. \emph{Nature Geoscience}, 14(5), 321--326. \href{https://doi.org/10.1038/s41561-021-00736-x}{doi:10.1038/s41561-021-00736-x}
\item Lions, J.-L., \& Magenes, E. (1972). \emph{Non-Homogeneous Boundary Value Problems and Applications}, Vol. I. Springer. \href{https://doi.org/10.1007/978-3-642-65161-8}{doi:10.1007/978-3-642-65161-8}
\item Meade, B. J. (2007). Algorithms for the calculation of exact displacements, strains, and stresses for triangular dislocation elements in a uniform elastic half space. \emph{Computers \& Geosciences}, 33(8), 1064--1075. \href{https://doi.org/10.1016/j.cageo.2006.12.003}{doi:10.1016/j.cageo.2006.12.003}
\item Mindlin, R. D. (1936). Force at a point in the interior of a semi-infinite solid. \emph{Physics}, 7(5), 195--202. \href{https://doi.org/10.1063/1.1745385}{doi:10.1063/1.1745385}
\item Nikkhoo, M., \& Walter, T. R. (2015). Triangular dislocation: an analytical, artefact-free solution. \emph{Geophysical Journal International}, 201(2), 1119--1141. \href{https://doi.org/10.1093/gji/ggv035}{doi:10.1093/gji/ggv035}
\item Okada, Y. (1985). Surface deformation due to shear and tensile faults in a half-space. \emph{Bulletin of the Seismological Society of America}, 75(4), 1135--1154. \href{https://doi.org/10.1785/bssa0750041135}{doi:10.1785/bssa0750041135}
\item Ozawa, S., Nishimura, T., Suito, H., Kobayashi, T., Tobita, M., \& Imakiire, T. (2011). Coseismic and postseismic slip of the 2011 magnitude-9 Tohoku-Oki earthquake. \emph{Nature}, 475(7356), 373--376. \href{https://doi.org/10.1038/nature10227}{doi:10.1038/nature10227}
\item Parker, R. L. (1994). \emph{Geophysical Inverse Theory}. Princeton University Press. \href{https://doi.org/10.1515/9780691206837}{doi:10.1515/9780691206837}
\item Rockafellar, R. T. (1970). \emph{Convex Analysis}. Princeton University Press. \href{https://doi.org/10.1515/9781400873173}{doi:10.1515/9781400873173}
\item Stark, P. B., \& Parker, R. L. (1995). Bounded-variable least-squares: an algorithm and applications. \emph{Computational Statistics}, 10(2), 129--141.
\item Sun, T., Wang, K., Iinuma, T., Hino, R., He, J., Fujimoto, H., Kido, M., Osada, Y., Miura, S., Ohta, Y., \& Hu, Y. (2014). Prevalence of viscoelastic relaxation after the 2011 Tohoku-oki earthquake. \emph{Nature}, 514(7520), 84--87. \href{https://doi.org/10.1038/nature13778}{doi:10.1038/nature13778}
\item Takamatsu, N., Muramatsu, H., Abe, S., Hatanaka, Y., Furuya, T., Kakiage, Y., Ohashi, K., Kato, C., Ohno, K., \& Kawamoto, S. (2023). New GEONET analysis strategy at GSI: daily coordinates of over 1300 GNSS CORS in Japan throughout the last quarter century. \emph{Earth, Planets and Space}, 75, 49. \href{https://doi.org/10.1186/s40623-023-01787-7}{doi:10.1186/s40623-023-01787-7}
\item Thomson, W. T. (1950). Transmission of elastic waves through a stratified solid medium. \emph{Journal of Applied Physics}, 21(2), 89--93. \href{https://doi.org/10.1063/1.1699629}{doi:10.1063/1.1699629}
\item Tomita, F. (2023). Pre-processed and modeled GNSS time-series after the 2011 Tohoku Earthquake {[}Dataset{]}. \emph{Zenodo}. \href{https://doi.org/10.5281/zenodo.8039450}{doi:10.5281/zenodo.8039450}
\item Tsirelson, B. S., Ibragimov, I. A., \& Sudakov, V. N. (1976). Norms of Gaussian sample functions. In \emph{Proceedings of the Third Japan--USSR Symposium on Probability Theory}, Lecture Notes in Mathematics 550, 20--41. Springer. \href{https://doi.org/10.1007/BFb0077482}{doi:10.1007/BFb0077482}
\item Wang, K., Hu, Y., \& He, J. (2012). Deformation cycles of subduction earthquakes in a viscoelastic Earth. \emph{Nature}, 484(7394), 327--332. \href{https://doi.org/10.1038/nature11032}{doi:10.1038/nature11032}
\item Wang, K., Liu, T., \& Sun, T. (2026). Shallow creep in the leaky stress shadow of locked zones of subduction megathrusts. \emph{Geophysical Research Letters}, 53(8), e2025GL120927. \href{https://doi.org/10.1029/2025gl120927}{doi:10.1029/2025gl120927}
\item Wang, K., \& Tr\'ehu, A. M. (2016). Invited review paper: Some outstanding issues in the study of great megathrust earthquakes. \emph{Journal of Geodynamics}, 98, 1--18. \href{https://doi.org/10.1016/j.jog.2016.03.010}{doi:10.1016/j.jog.2016.03.010}
\item Wang, R., Lorenzo-Mart\'{\i}n, F., \& Roth, F. (2006). PSGRN/PSCMP---a new code for calculating co- and post-seismic deformation, geoid and gravity changes based on the viscoelastic-gravitational dislocation theory. \emph{Computers \& Geosciences}, 32(4), 527--541. \href{https://doi.org/10.1016/j.cageo.2005.08.006}{doi:10.1016/j.cageo.2005.08.006}
\item Watanabe, S., Ishikawa, T., Nakamura, Y., \& Yokota, Y. (2021). Co- and postseismic slip behaviors extracted from decadal seafloor geodesy after the 2011 Tohoku-oki earthquake. \emph{Earth, Planets and Space}, 73, 162. \href{https://doi.org/10.1186/s40623-021-01487-0}{doi:10.1186/s40623-021-01487-0} (dataset \href{https://doi.org/10.5281/zenodo.4628550}{doi:10.5281/zenodo.4628550})
\item Wei, S., Graves, R., Helmberger, D., Avouac, J.-P., \& Jiang, J. (2012). Sources of shaking and flooding during the Tohoku-Oki earthquake: A mixture of rupture styles. \emph{Earth and Planetary Science Letters}, 333--334, 91--100. \href{https://doi.org/10.1016/j.epsl.2012.04.006}{doi:10.1016/j.epsl.2012.04.006}
\item Yamazaki, Y., Cheung, K. F., \& Lay, T. (2018). A self-consistent fault slip model for the 2011 Tohoku earthquake and tsunami. \emph{Journal of Geophysical Research: Solid Earth}, 123(2), 1435--1458. \href{https://doi.org/10.1002/2017jb014749}{doi:10.1002/2017jb014749}
\end{list}}

\end{document}